\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem,tikz}
\usetikzlibrary{arrows.meta}

\DisableLigatures{encoding = *, family = lmtt}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters (research contact)},pdftitle={A sharp nine-vertex bound for invasion patterns on feeding trees}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathrm F}
\newcommand{\PP}{\mathrm P}

\allowdisplaybreaks[2]
\begin{document}
\title[Nine vertices for invasion patterns]{A sharp nine-vertex bound for invasion patterns on feeding trees}
\author{Josh Winters (research contact)}
\date{2 January 2027}
\subjclass[2020]{Primary 92D25, 05C05. Secondary 05C85, 68V15}
\keywords{invasion graph, community assembly, Lotka--Volterra system, tree, signed subdivision}
\begin{abstract}
Which feeding trees admit a cycle of equilibrium replacements?
For self-limited Lotka--Volterra systems with unrestricted intrinsic
growth and opposite effects across each feeding link, we give an
exact criterion. The tree must contain a subdivision of one of
24 oriented trees, with odd length and prescribed sign product
on each replacement path. These patterns are minimal and the
largest have nine vertices. Even if one allows neutral losses
and imposes no entry test, the same patterns are necessary.
Conversely, each match permits strict replacements with one
entrant per step and a globally attracting equilibrium in the
positive orthant at the same coefficients. Six steps and six
species changing membership suffice, both sharply.
The exclusion proof compares predator pressure across intervals
of absence. We also determine the shortest serial length,
give a linear-time recognition algorithm and count the trees
excluding cycles. Allowing separate increasing response curves
on different links changes the list to 25 patterns.
\end{abstract}
\maketitle

\section{The question and the bounds}

A feeding tree has no loops, yet a sequence of invasions can
return a community to its starting point \cite{S}. Which features
of the feeding map make such a return possible? A negative answer
for a given map rules out cycles for every choice of interaction
strengths. A positive answer requires one choice that sustains
all the replacements. For instance, on a chain of nine species,
reversing the first and last links of a consistently directed chain
permits a cycle. Deleting either end then rules out every cycle.
A test based only on the degrees of the species would miss the
distinction between these directions.

Consider a finite tree with one direction on each edge. Write $i\to j$
when $i$ eats $j$. The abundance $x_i$ has per capita growth rate
\[
 \dot x_i=x_i r_i(x),\qquad
 r_i(x)=b_i-d_i x_i+\sum_{j\sim i}K_{ij}x_j,
 \qquad b_i\in\R,\quad d_i>0,\quad K_{ij}>0>K_{ji}
 \quad(i\to j).
\]
There are no other interactions. A community is an equilibrium in
the nonnegative orthant, with membership given by its positive
coordinates. For two distinct communities $x,y$ put an arrow
$x\to y$ under any of the following rules.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Departure.} If $x_i>0=y_i$ then $r_i(y)\le0$.
\item \emph{Strict.} If $x_i>0=y_i$ then $r_i(y)<0$, and if
$y_i>0=x_i$ then $r_i(x)>0$.
\item \emph{Serial strict.} The strict rule holds and exactly one
species enters. Any number may leave.
\end{itemize}
A tree is positive for a rule if \emph{one} assignment of all its
coefficients permits a directed cycle. We count cycles of length
at least two, with distinct rows before the return.
A cycle here is in a graph of
equilibria. It need not describe a periodic solution of the differential
equations. Invasion graphs and their connection with coexistence are
discussed in \cite{HS,SS}. We ask about possibility with interaction
strengths unspecified.

Read an edge as $+$ from consumer to food and $-$ in reverse.
Write $H\preceq G$ if a subdivision of $H$ occurs in $G$, each
edge replaced by an odd path whose sign product agrees with the
original sign. The paths meet only at their prescribed common ends.
Reversing an odd path reverses its sign, so the test is unambiguous.
A match need not use the whole host. For example a $+$ link
can be replaced by $+--$ or $-+-$, but not by $++-$ or $--$.
Concatenating odd paths multiplies their signs, so $\preceq$ is
transitive. Minimality is understood up to directed isomorphism.

\begin{theorem}\label{main}
For every oriented tree $G$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $G$ is positive for departure.
\item $G$ contains one of the patterns of Table~\ref{list} under $\preceq$.
\item $G$ admits a serial strict cycle of length at most six with
at most six species changing membership, together with a positive
full equilibrium at the same coefficients.
\item $G$ is positive for the strict rule.
\end{enumerate}
The list is irredundant. Its seven patterns of order six, twelve of
order eight and five of order nine are all the minimal positive trees
for each rule.
\end{theorem}

\begin{theorem}\label{bounds}
Nine is the smallest possible universal order bound on the minimal
patterns. Six is the smallest possible universal bound on the number of
species changing membership. Six is also the smallest possible bound on
length, even allowing simultaneous entrants and the departure rule.
The latter lower bound uses a computer-assisted five-row exclusion.
All three lower bounds hold on the same nine-vertex path.
\end{theorem}

\begin{theorem}\label{algorithm}
A match or its absence can be determined in linear time on an
adjacency list, counting operations on vertex indices and a fixed
number of bits per directed edge. In the positive case one can give
integer coefficients and integer coordinates of all the communities
and the full equilibrium in \textup{(iii)}, each using $O(\log(2+|G|))$ bits.
\end{theorem}

The bound nine counts vertices \emph{before} subdivision.
In particular, searching for literal subtrees on at most nine vertices
would be insufficient. For example insert two further forward links
in the middle of the nine-species example, obtaining the word
$-++++++++-$. It contains $P_7$ by shortening three consecutive
forward links to one. Every subpath on at most nine vertices has
at most one turn. Shortening odd segments cannot introduce a
second turn, since at most one segment can meet both sign blocks.

The coefficients may be chosen afresh when changing the rule. The bounds do not control
the lengths of cycles at specified coefficients \cite{long}.
Even a nine-vertex pattern may need many species to implement its
links in a particular host. The requirement $b_i<0$ for every
consumer would be a different question. In particular absorbing a
constant food supply into $b_i$ need not respect that requirement.

\begin{corollary}\label{connect}
The same patterns characterize the possibility of a cycle of
heteroclinic connections. Whenever possible there are coefficients
with such a cycle of length at most six on the boundary, for which
every strictly positive solution tends to the same positive equilibrium.
\end{corollary}
\begin{proof}
Put $D=\operatorname{diag}(d_i)$. The matrix $K-D$ is Volterra--Lyapunov stable. Indeed positive
weights $\lambda_i$ making $\lambda_i K_{ij}=-\lambda_j K_{ji}$
are assigned along the tree from any root. With
$\Lambda=\operatorname{diag}(\lambda)$ the identity
$\Lambda(K-D)+(K-D)^\top\Lambda=-2\Lambda D\prec0$
also holds on every principal subsystem.

For such a system, two distinct nonnegative equilibria $x,y$
with supports $I,J$ admit a connection from $x$ to $y$ exactly when
\[
 r_j(x)>0\quad(j\in J\setminus I),\qquad
 r_i(y)\le0\quad(i\in I\setminus J)
\]
by \cite[Theorem~3.2]{BKL}. In particular every strict arrow
suffices. The departure condition alone is necessary even by
direct inspection. A species present at $x$ stays positive along
the connection and cannot tend to zero at $y$ if its limiting
per capita rate is positive. Thus Theorems~\ref{main}
and~\ref{bounds} apply. For the full equilibrium $z$
in (iii), the function
\[
 \sum_i\lambda_i\big(x_i-z_i-z_i\log(x_i/z_i)\big)
\]
has compact sublevel sets inside the positive orthant and
derivative $-\sum_i\lambda_i d_i(x_i-z_i)^2$. This gives convergence
there. No strict arrow can start at the full equilibrium, since
it has no missing species and a departure back to a smaller
support is impossible. Indeed the latter would make the target
saturated on the full tree, whereas for a distinct target $y$
\[
 (z-y)^\top\operatorname{diag}(\lambda)r(y)
 =\sum_i\lambda_i d_i(z_i-y_i)^2>0.
\]
Thus all the cycle equilibria are on the boundary.
The connections can be taken there as well. For any cycle
step the union of the supports cannot be full, by the same
saturation argument. Restrict to $I\cup J$. The two equilibria
and the tested rates are unchanged because all other coordinates
vanish at both ends. Apply the connection theorem on this
subsystem and extend the orbit by zeros.

For the serial strict steps used here one can also construct the
connection directly. On $U=I\cup J$ the Jacobian at $x$ is block
triangular. Its resident block $\operatorname{diag}(x_I)(K-D)_{II}$
is stable by the diagonal Lyapunov weight
$\operatorname{diag}(\lambda_i/x_i)_{i\in I}$. Its other diagonal
block is the positive rate of the sole entrant. The unstable
eigenvector has a nonzero entrant coordinate, so one branch of
the local unstable manifold lies in the positive orthant on $U$.
For a point $w$ there, use the preceding Lyapunov function with
reference $y$ and interpret the summand for $y_i=0$ as
$\lambda_i w_i$. Its derivative is
\[
 \sum_{i\in U\setminus J}\lambda_i w_i r_i(y)
 -\sum_{i\in U}\lambda_i d_i(w_i-y_i)^2 .
\]
The first sum is nonpositive. Sublevel sets bound the orbit and
keep the $J$ coordinates away from zero. On their closure the
derivative vanishes only at $y$, so the branch converges to $y$.
\end{proof}

\subsection*{Robustness}
Whenever a match exists, the cycle and full equilibrium in
Theorem~\ref{main}(iii) persist on a nonempty open set of
coefficients, in the space with these fixed links and signs.
Every principal matrix of $D-K$
is invertible by the weighted quadratic form above. Thus all the
support solutions vary continuously, and the required inequalities
are strict. We can even avoid every neutral missing-species rate
on every feasible support. At fixed $D,K$ the vanishing of such
a rate defines a proper hyperplane in $b$, since the resident
solution is independent of the missing species' intercept. Remove
these finitely many hyperplanes and use continuity again.

\subsection*{Relation to the finiteness problem}
Senge \cite{S} exhibited cycles without feeding loops.
If directions can also be chosen, a tree excludes all cycles
precisely when one of its two colour classes has at most two
vertices \cite[Theorem~1]{undirected}. The directions here are
part of the input. The path
classification \cite{path} uses the distances between turns. The
finite-pattern theorem \cite{finite} uses a four-colour form of
Kruskal's theorem to obtain two finite lists, without giving an
order bound or identifying the lists with one another.
The computation through eight species \cite{eight} and the subsequent
order-nine work \cite{nine} supply the candidate patterns.
For example, $N$ is the tree of \cite[Section~1, equation~(1)]{nine}.
No result from that unpublished computation is needed here.
We give a direct proof of completeness for arbitrary order. The
necessity proof below uses no small-tree computation. For
sufficiency we check the printed rational examples and prove
the subdivision rule. Irredundancy uses a finite containment
test. The length lower bound with simultaneous arrivals uses a
separate finite check in Section~\ref{sharp}. The supplement
includes the data, programs and recorded outputs for these tests.

\subsection*{How the proof works}
Section~\ref{pos} proves sufficiency. For the converse, start with
a smallest counterexample. In a branch with all links pointing
toward the attachment, the predators reach their minima when the
attachment does. Section~\ref{comparisons} proves this even when
species disappear and return. Two changes of feeding direction
sufficiently far apart already give a path pattern. This leaves
just three possible maximum distances between such changes,
namely one, two and four. Section~\ref{geometry} handles one and
four. For distance two the obstruction is at a single centre.
Sections~\ref{two}--\ref{pressuresec} show why its neighbouring
branches cannot collectively support a cycle. The crucial issue is
that during an absence the centre imposes a rate inequality only
at the instant it leaves. We compare directly across the remaining
absence. The proof of Theorem~\ref{main} ends in
Section~\ref{pressuresec}. No later refinement is needed for the classification.

\section{Patterns and positive certificates}\label{pos}

In Table~\ref{list} a path word gives successive signs on vertices
$0,1,\ldots$ from left to right. For a branching tree $ij$ means
$i\to j$. Figure~\ref{gallery} displays the branching patterns.
Their labels will allow us to refer directly to small local
configurations throughout the proof.

\begin{table}[!t]
\caption{The full list and strict serial certificates. The damping
mask is $M$. Column $b$ gives the growth rates in vertex order.
The right column gives the successive supports.}\label{list}
\centering
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.25}
\footnotesize
\begin{tabular}{@{}llr@{\hspace{8pt}}ll@{}}
\toprule
 & Directions & $M$ & $b$ & Cycle\\
\midrule
$H$ & \texttt{10 02 30 14 51} & 24 & \texttt{3,-3,4,-2,4,-2} & \texttt{7,35,11,19}\\
$S_+$ & \texttt{01 02 30 14 52} & 41 & \texttt{-1,3,4,-2,4,-1} & \texttt{13,29,53,19,11}\\
$S_-$ & \texttt{10 20 03 14 52} & 25 & \texttt{4,-3,-2,4,4,-1} & \texttt{13,29,53,19,11}\\
\midrule
$P_{1}$ & \texttt{+--+-} & 0 & \texttt{-2,2,-1,-2,2,-1} & \texttt{30,27,51,54}\\
$P_{2}$ & \texttt{-+-+-} & 0 & \texttt{2,-2,3,-3,2,-2} & \texttt{30,27,51,54}\\
$P_{3}$ & \texttt{+---+} & 16 & \texttt{-2,2,-1,1,-2,2} & \texttt{30,27,51,54}\\
$P_{4}$ & \texttt{-+--+} & 0 & \texttt{2,-2,3,1,-2,2} & \texttt{30,27,51,54}\\
\midrule
$P_{5}$ & \texttt{+----++-} & 16 & \texttt{-2,6,-1,1,2,-6,-1,6,-2} & \texttt{251,499,502,446,415,223}\\
$P_{6}$ & \texttt{-++--++-} & 16 & \texttt{2,-6,1,7,2,-6,-6,7,-7} & \texttt{254,502,499,443,415,223}\\
$P_{7}$ & \texttt{-++++++-} & 16 & \texttt{2,-5,1,-1,2,2,-1,5,-2} & \texttt{254,502,499,443,415,223}\\
$P_{8}$ & \texttt{-++----+} & 16 & \texttt{2,-5,1,7,2,-1,1,-5,2} & \texttt{415,446,502,499,251,223}\\
\midrule
$A_-$ & \texttt{10 20 30 14 51 26 72} & 56 & \texttt{6,-5,-4,-3,4,-1,3,-1} & \texttt{31,87,55,167,143}\\
$A_+$ & \texttt{01 02 03 14 51 26 72} & 200 & \texttt{-10,9,9,10,3,-2,8,-6} & \texttt{47,79,87,199,167}\\
$B_-$ & \texttt{10 20 30 14 51 26 73} & 114 & \texttt{7,-2,-2,-1,5,-1,4,-1} & \texttt{55,59,171,143,159,87}\\
$B_+$ & \texttt{01 02 03 14 51 26 73} & 178 & \texttt{-14,14,14,15,6,-1,10,-1} & \texttt{55,59,171,143,159,87}\\
$C_-$ & \texttt{10 20 03 41 52 46 74} & 202 & \texttt{3,6,-1,54,-15,-1,16,-1} & \texttt{31,93,221,245,211,155}\\
$C_+$ & \texttt{01 02 30 14 25 46 74} & 202 & \texttt{-32,23,33,-32,23,33,33,-22} & \texttt{31,91,211,243,181,157}\\
\midrule
$D_{++}$ & \texttt{10 02 30 41 45 56 76} & 14 & \texttt{13,-5,19,-13,-19,-1,19,-2} & \texttt{111,123,243,215,207}\\
$D_{-+}$ & \texttt{01 02 30 14 45 56 76} & 14 & \texttt{-15,19,19,-13,9,-1,19,-2} & \texttt{111,123,243,215,207}\\
$D_{+-}$ & \texttt{10 02 30 41 54 65 67} & 78 & \texttt{19,10,9,-1,-1,15,-18,16} & \texttt{111,207,219,243,119}\\
$D_{--}$ & \texttt{01 02 30 14 54 65 67} & 14 & \texttt{-7,16,20,-14,20,1,-19,2} & \texttt{111,207,219,243,119}\\
\midrule
$E_-$ & \texttt{10 20 30 41 15 26 74} & 44 & \texttt{6,-2,-3,-1,-1,3,4,-2} & \texttt{31,79,103,55,151}\\
$E_+$ & \texttt{10 02 30 14 15 26 74} & 9 & \texttt{6,-7,3,-2,7,6,4,-3} & \texttt{31,155,179,183,87}\\
\midrule
$N$ & \texttt{10 02 30 41 25 64 47 86} & 138 & \texttt{5,-3,9,-8,-8,5,-2,9,-1} & \texttt{31,155,211,243,247,375}\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=.51cm,y=.51cm,
    site/.style={circle,fill=teal!70!black,inner sep=0pt,minimum size=4.1pt},
    eats/.style={-{Stealth[length=4.4pt,width=3.9pt]},line width=.56pt,shorten >=1pt}]
\begin{scope}[shift={(0,0)}]
\node[site] (v27n0) at (-0.75,0) {};
\node[site] (v27n1) at (0.75,0) {};
\node[site] (v27n2) at (-2,1) {};
\node[site] (v27n3) at (-2,-1) {};
\node[site] (v27n4) at (2,1) {};
\node[site] (v27n5) at (2,-1) {};
\draw[eats] (v27n1) -- (v27n0);
\draw[eats] (v27n0) -- (v27n2);
\draw[eats] (v27n3) -- (v27n0);
\draw[eats] (v27n1) -- (v27n4);
\draw[eats] (v27n5) -- (v27n1);
\node[font=\small] at (0,-2.32) {$H$};
\end{scope}
\begin{scope}[shift={(7.8,0)}]
\node[site] (v64n0) at (0,0) {};
\node[site] (v64n1) at (-1.25,0.5) {};
\node[site] (v64n2) at (1.25,0.5) {};
\node[site] (v64n3) at (0,-1.35) {};
\node[site] (v64n4) at (-2.5,1) {};
\node[site] (v64n5) at (2.5,1) {};
\draw[eats] (v64n0) -- (v64n1);
\draw[eats] (v64n0) -- (v64n2);
\draw[eats] (v64n3) -- (v64n0);
\draw[eats] (v64n1) -- (v64n4);
\draw[eats] (v64n5) -- (v64n2);
\node[font=\small] at (0,-2.32) {$S_+$};
\end{scope}
\begin{scope}[shift={(15.6,0)}]
\node[site] (v65n0) at (0,0) {};
\node[site] (v65n1) at (-1.25,0.5) {};
\node[site] (v65n2) at (1.25,0.5) {};
\node[site] (v65n3) at (0,-1.35) {};
\node[site] (v65n4) at (-2.5,1) {};
\node[site] (v65n5) at (2.5,1) {};
\draw[eats] (v65n1) -- (v65n0);
\draw[eats] (v65n2) -- (v65n0);
\draw[eats] (v65n0) -- (v65n3);
\draw[eats] (v65n1) -- (v65n4);
\draw[eats] (v65n5) -- (v65n2);
\node[font=\small] at (0,-2.32) {$S_-$};
\end{scope}
\begin{scope}[shift={(23.4,0)}]
\node[site] (v4687n0) at (-1.1,0) {};
\node[site] (v4687n1) at (0,0) {};
\node[site] (v4687n2) at (-2.1,0.8) {};
\node[site] (v4687n3) at (-2.25,-0.9) {};
\node[site] (v4687n4) at (1.1,0) {};
\node[site] (v4687n5) at (-3.1,1.6) {};
\node[site] (v4687n6) at (2.1,0.8) {};
\node[site] (v4687n7) at (2.25,-0.9) {};
\node[site] (v4687n8) at (3.1,1.6) {};
\draw[eats] (v4687n1) -- (v4687n0);
\draw[eats] (v4687n0) -- (v4687n2);
\draw[eats] (v4687n3) -- (v4687n0);
\draw[eats] (v4687n4) -- (v4687n1);
\draw[eats] (v4687n2) -- (v4687n5);
\draw[eats] (v4687n6) -- (v4687n4);
\draw[eats] (v4687n4) -- (v4687n7);
\draw[eats] (v4687n8) -- (v4687n6);
\node[font=\small] at (0,-2.32) {$N$};
\end{scope}
\begin{scope}[shift={(0,-4.9)}]
\node[site] (v171n0) at (0,-0.15) {};
\node[site] (v171n1) at (-1.45,0.25) {};
\node[site] (v171n2) at (1.45,0.25) {};
\node[site] (v171n3) at (0,-1.5) {};
\node[site] (v171n4) at (-2.5,1.3) {};
\node[site] (v171n5) at (-2.65,-0.55) {};
\node[site] (v171n6) at (2.5,1.3) {};
\node[site] (v171n7) at (2.65,-0.55) {};
\draw[eats] (v171n1) -- (v171n0);
\draw[eats] (v171n2) -- (v171n0);
\draw[eats] (v171n3) -- (v171n0);
\draw[eats] (v171n1) -- (v171n4);
\draw[eats] (v171n5) -- (v171n1);
\draw[eats] (v171n2) -- (v171n6);
\draw[eats] (v171n7) -- (v171n2);
\node[font=\small] at (0,-2.32) {$A_-$};
\end{scope}
\begin{scope}[shift={(7.8,-4.9)}]
\node[site] (v172n0) at (0,-0.15) {};
\node[site] (v172n1) at (-1.45,0.25) {};
\node[site] (v172n2) at (1.45,0.25) {};
\node[site] (v172n3) at (0,-1.5) {};
\node[site] (v172n4) at (-2.5,1.3) {};
\node[site] (v172n5) at (-2.65,-0.55) {};
\node[site] (v172n6) at (2.5,1.3) {};
\node[site] (v172n7) at (2.65,-0.55) {};
\draw[eats] (v172n0) -- (v172n1);
\draw[eats] (v172n0) -- (v172n2);
\draw[eats] (v172n0) -- (v172n3);
\draw[eats] (v172n1) -- (v172n4);
\draw[eats] (v172n5) -- (v172n1);
\draw[eats] (v172n2) -- (v172n6);
\draw[eats] (v172n7) -- (v172n2);
\node[font=\small] at (0,-2.32) {$A_+$};
\end{scope}
\begin{scope}[shift={(15.6,-4.9)}]
\node[site] (v225n0) at (0,-0.25) {};
\node[site] (v225n1) at (-1.45,0.25) {};
\node[site] (v225n2) at (1.45,0.25) {};
\node[site] (v225n3) at (0,-1.5) {};
\node[site] (v225n4) at (-2.5,1.3) {};
\node[site] (v225n5) at (-2.65,-0.55) {};
\node[site] (v225n6) at (2.7,0.75) {};
\node[site] (v225n7) at (1.45,-1.5) {};
\draw[eats] (v225n1) -- (v225n0);
\draw[eats] (v225n2) -- (v225n0);
\draw[eats] (v225n3) -- (v225n0);
\draw[eats] (v225n1) -- (v225n4);
\draw[eats] (v225n5) -- (v225n1);
\draw[eats] (v225n2) -- (v225n6);
\draw[eats] (v225n7) -- (v225n3);
\node[font=\small] at (0,-2.32) {$B_-$};
\end{scope}
\begin{scope}[shift={(23.4,-4.9)}]
\node[site] (v226n0) at (0,-0.25) {};
\node[site] (v226n1) at (-1.45,0.25) {};
\node[site] (v226n2) at (1.45,0.25) {};
\node[site] (v226n3) at (0,-1.5) {};
\node[site] (v226n4) at (-2.5,1.3) {};
\node[site] (v226n5) at (-2.65,-0.55) {};
\node[site] (v226n6) at (2.7,0.75) {};
\node[site] (v226n7) at (1.45,-1.5) {};
\draw[eats] (v226n0) -- (v226n1);
\draw[eats] (v226n0) -- (v226n2);
\draw[eats] (v226n0) -- (v226n3);
\draw[eats] (v226n1) -- (v226n4);
\draw[eats] (v226n5) -- (v226n1);
\draw[eats] (v226n2) -- (v226n6);
\draw[eats] (v226n7) -- (v226n3);
\node[font=\small] at (0,-2.32) {$B_+$};
\end{scope}
\begin{scope}[shift={(0,-9.8)}]
\node[site] (v255n0) at (-1.2,0) {};
\node[site] (v255n1) at (0,0) {};
\node[site] (v255n2) at (-2.2,0.8) {};
\node[site] (v255n3) at (-2.3,-0.85) {};
\node[site] (v255n4) at (1.2,0) {};
\node[site] (v255n5) at (-3.15,1.65) {};
\node[site] (v255n6) at (2.3,0.85) {};
\node[site] (v255n7) at (2.3,-0.85) {};
\draw[eats] (v255n1) -- (v255n0);
\draw[eats] (v255n2) -- (v255n0);
\draw[eats] (v255n0) -- (v255n3);
\draw[eats] (v255n4) -- (v255n1);
\draw[eats] (v255n5) -- (v255n2);
\draw[eats] (v255n4) -- (v255n6);
\draw[eats] (v255n7) -- (v255n4);
\node[font=\small] at (0,-2.32) {$C_-$};
\end{scope}
\begin{scope}[shift={(7.8,-9.8)}]
\node[site] (v262n0) at (-1.2,0) {};
\node[site] (v262n1) at (0,0) {};
\node[site] (v262n2) at (-2.2,0.8) {};
\node[site] (v262n3) at (-2.3,-0.85) {};
\node[site] (v262n4) at (1.2,0) {};
\node[site] (v262n5) at (-3.15,1.65) {};
\node[site] (v262n6) at (2.3,0.85) {};
\node[site] (v262n7) at (2.3,-0.85) {};
\draw[eats] (v262n0) -- (v262n1);
\draw[eats] (v262n0) -- (v262n2);
\draw[eats] (v262n3) -- (v262n0);
\draw[eats] (v262n1) -- (v262n4);
\draw[eats] (v262n2) -- (v262n5);
\draw[eats] (v262n4) -- (v262n6);
\draw[eats] (v262n7) -- (v262n4);
\node[font=\small] at (0,-2.32) {$C_+$};
\end{scope}
\begin{scope}[shift={(15.6,-9.8)}]
\node[site] (v354n0) at (0,-0.1) {};
\node[site] (v354n1) at (-1.25,0.3) {};
\node[site] (v354n2) at (1.3,0.3) {};
\node[site] (v354n3) at (0,-1.45) {};
\node[site] (v354n4) at (-2.2,1.1) {};
\node[site] (v354n5) at (-2.45,-0.6) {};
\node[site] (v354n6) at (2.55,0.65) {};
\node[site] (v354n7) at (-3.32,1.1) {};
\draw[eats] (v354n1) -- (v354n0);
\draw[eats] (v354n2) -- (v354n0);
\draw[eats] (v354n3) -- (v354n0);
\draw[eats] (v354n4) -- (v354n1);
\draw[eats] (v354n1) -- (v354n5);
\draw[eats] (v354n2) -- (v354n6);
\draw[eats] (v354n7) -- (v354n4);
\node[font=\small] at (0,-2.32) {$E_-$};
\end{scope}
\begin{scope}[shift={(23.4,-9.8)}]
\node[site] (v356n0) at (-1.25,0.3) {};
\node[site] (v356n1) at (0,-0.1) {};
\node[site] (v356n2) at (-2.2,1.1) {};
\node[site] (v356n3) at (-2.45,-0.6) {};
\node[site] (v356n4) at (1.3,0.3) {};
\node[site] (v356n5) at (0,-1.45) {};
\node[site] (v356n6) at (-3.32,1.1) {};
\node[site] (v356n7) at (2.55,0.65) {};
\draw[eats] (v356n1) -- (v356n0);
\draw[eats] (v356n0) -- (v356n2);
\draw[eats] (v356n3) -- (v356n0);
\draw[eats] (v356n1) -- (v356n4);
\draw[eats] (v356n1) -- (v356n5);
\draw[eats] (v356n2) -- (v356n6);
\draw[eats] (v356n7) -- (v356n4);
\node[font=\small] at (0,-2.32) {$E_+$};
\end{scope}
\begin{scope}[shift={(0,-14.700000000000001)}]
\node[site] (v305n0) at (-1.85,0) {};
\node[site] (v305n1) at (-0.8,0) {};
\node[site] (v305n2) at (-2.88,1) {};
\node[site] (v305n3) at (-2.88,-1) {};
\node[site] (v305n4) at (0.25,0) {};
\node[site] (v305n5) at (1.3,0) {};
\node[site] (v305n6) at (2.35,0) {};
\node[site] (v305n7) at (3.25,0.9) {};
\draw[eats] (v305n1) -- (v305n0);
\draw[eats] (v305n0) -- (v305n2);
\draw[eats] (v305n3) -- (v305n0);
\draw[eats] (v305n4) -- (v305n1);
\draw[eats] (v305n4) -- (v305n5);
\draw[eats] (v305n5) -- (v305n6);
\draw[eats] (v305n7) -- (v305n6);
\node[font=\small] at (0,-2.32) {$D_{++}$};
\end{scope}
\begin{scope}[shift={(7.8,-14.700000000000001)}]
\node[site] (v307n0) at (-1.85,0) {};
\node[site] (v307n1) at (-0.8,0) {};
\node[site] (v307n2) at (-2.88,1) {};
\node[site] (v307n3) at (-2.88,-1) {};
\node[site] (v307n4) at (0.25,0) {};
\node[site] (v307n5) at (1.3,0) {};
\node[site] (v307n6) at (2.35,0) {};
\node[site] (v307n7) at (3.25,0.9) {};
\draw[eats] (v307n0) -- (v307n1);
\draw[eats] (v307n0) -- (v307n2);
\draw[eats] (v307n3) -- (v307n0);
\draw[eats] (v307n1) -- (v307n4);
\draw[eats] (v307n4) -- (v307n5);
\draw[eats] (v307n5) -- (v307n6);
\draw[eats] (v307n7) -- (v307n6);
\node[font=\small] at (0,-2.32) {$D_{-+}$};
\end{scope}
\begin{scope}[shift={(15.6,-14.700000000000001)}]
\node[site] (v310n0) at (-1.85,0) {};
\node[site] (v310n1) at (-0.8,0) {};
\node[site] (v310n2) at (-2.88,1) {};
\node[site] (v310n3) at (-2.88,-1) {};
\node[site] (v310n4) at (0.25,0) {};
\node[site] (v310n5) at (1.3,0) {};
\node[site] (v310n6) at (2.35,0) {};
\node[site] (v310n7) at (3.25,0.9) {};
\draw[eats] (v310n1) -- (v310n0);
\draw[eats] (v310n0) -- (v310n2);
\draw[eats] (v310n3) -- (v310n0);
\draw[eats] (v310n4) -- (v310n1);
\draw[eats] (v310n5) -- (v310n4);
\draw[eats] (v310n6) -- (v310n5);
\draw[eats] (v310n6) -- (v310n7);
\node[font=\small] at (0,-2.32) {$D_{+-}$};
\end{scope}
\begin{scope}[shift={(23.4,-14.700000000000001)}]
\node[site] (v312n0) at (-1.85,0) {};
\node[site] (v312n1) at (-0.8,0) {};
\node[site] (v312n2) at (-2.88,1) {};
\node[site] (v312n3) at (-2.88,-1) {};
\node[site] (v312n4) at (0.25,0) {};
\node[site] (v312n5) at (1.3,0) {};
\node[site] (v312n6) at (2.35,0) {};
\node[site] (v312n7) at (3.25,0.9) {};
\draw[eats] (v312n0) -- (v312n1);
\draw[eats] (v312n0) -- (v312n2);
\draw[eats] (v312n3) -- (v312n0);
\draw[eats] (v312n1) -- (v312n4);
\draw[eats] (v312n5) -- (v312n4);
\draw[eats] (v312n6) -- (v312n5);
\draw[eats] (v312n6) -- (v312n7);
\node[font=\small] at (0,-2.32) {$D_{--}$};
\end{scope}
\end{tikzpicture}
\caption{The sixteen branching patterns. Arrows run from consumer to
food. Each displayed link also permits signed odd expansion.}\label{gallery}
\end{figure}

Use skew effects of magnitude one on each listed tree. In any mask,
bit $i$ has value $2^i$. Damping is $1/2$ on the bits of $M$ and
$1/100$ elsewhere. Each growth rate is a nonzero integer of absolute
value at most 54. A cycle is given by the masks of its successive
communities, including a return from the last to the first.

\begin{lemma}\label{witness}
Each row of Table~\ref{list} gives a serial strict cycle and a
positive full equilibrium.
\end{lemma}
\begin{proof}
Here are full arithmetic instructions for the finite check. For a mask
$S$ put $x_i=0$ off $S$ and start with $(a_i,f_i)=(b_i,d_i)$ on $S$.
Root every component of $S$ arbitrarily. Working from the bottom,
for every child $i$ with parent $j$ set
\[
 (a_j,f_j)\ \longleftarrow\
 (a_j+K_{ji}a_i/f_i,\ f_j+1/f_i).
\]
These are exactly the equations after substituting the child's affine
response. All divisors are positive. Recover each root as $a_i/f_i$ and
then each child as $(a_i+K_{ij}x_j)/f_i$. For each listed row and each
successive pair of masks $S,T$, direct substitution gives
\[
 \min_{i\in S}x_i(S)>0,\quad |T\setminus S|=1,\quad
 r_i(x(S))>0\ (i\in T\setminus S),\quad
 r_j(x(T))<0\ (j\in S\setminus T).
\]
On the full mask the same recurrence gives strictly positive
coordinates throughout. The complete check amounts to 124
cycle rows and 24 full equilibria.

To read the first arrow of $H$, masks 7 and 35 represent
$\{0,1,2\}$ and $\{0,1,5\}$. Multiplying the two equilibrium
vectors by $20001$ gives, respectively,
\[
 (70300,1029700,970400,0,0,0),\qquad
 (1030300,49700,0,0,0,969800).
\]
Species 5 enters with rate $989698/20001$ at the source. Species 2
leaves with rate $-950296/20001$ at the target.
Species 3 also has positive source rate, $30298/20001$.
It remains absent on this step. Seriality counts entrants,
with no requirement that all potential invaders enter.

For $N$ the smallest resident abundance, entry rate and negated
departure rate along the cycle are respectively
$23687210500/20612070601$, $458798/120801$ and $17895/2050601$.
The supplement gives rational arithmetic for each row.
\end{proof}

\begin{lemma}\label{stretch}
Replacing a link by any signed odd expansion preserves a strict
or departure cycle with the same changes of membership.
\end{lemma}
\begin{proof}
We may take skew effects. For general opposite coefficients,
multiply the rates by the positive weights used in
Corollary~\ref{connect}, which leaves the equilibrium tests unchanged.
Replace a coefficient $k=K_{ij}$ by a path
$i,u,v,j$ with forward coefficients $a,h,c$, where $|a|=|h|=1$ and
$c=k(1+\delta^2)/(ah)$ for $\delta>0$. The three signs are prescribed
and have the right product. Take damping $\delta$ at both new
vertices and intercepts $(\delta-h)L,(\delta+h)L$. Then
\[
 \binom{x_u}{x_v}=\binom LL+
 \frac1{1+\delta^2}
 \begin{pmatrix}\delta&h\\-h&\delta\end{pmatrix}
 \binom{-a x_i}{c x_j}.
\]
Elimination restores $k$ and $-k$, adding damping
$\delta a^2/(1+\delta^2)$ and $\delta c^2/(1+\delta^2)$ at the ends.
Deduct both additions in advance, taking $\delta$ small enough.
Change the two intercepts by $-aL,cL$. All original rates agree
exactly and sufficiently large $L$ keeps both species present on
each row. Any admissible path is built by reversing successive
contractions of three links to their product. Perform the
expansions successively. At each step choose $\delta$ using the
\emph{remaining} positive dampings at the two endpoints, then $L$
using all current rows, including the full equilibrium if supplied.
Exact agreement of the original rates preserves even neutral
losses, and no new species switches. For a departure cycle we
can keep all unused species absent throughout, with arbitrary
admissible links, so that their presence in the tree changes
no tested rate.
Only after these finitely many steps do we add exterior links,
including any attached at new interior vertices.
For a strict cycle with a positive full equilibrium, take unused
species present with unit growth and
damping, first decoupled and then with sufficiently small skew links.
Every principal matrix is invertible at zero coupling by
positive damping and skew symmetry. The finitely many support
solutions vary continuously, preserving all required strict signs. This is the substitution of \cite{path,finite}.
Section~\ref{realize} gives an exact alternative.
\end{proof}

This proves (ii) $\Rightarrow$ (iii). The definitions give
(iii) $\Rightarrow$ (iv) $\Rightarrow$ (i). We turn to necessity.

\section{Comparisons on a least counterexample}\label{comparisons}

Assume a tree of least order admits a departure cycle and avoids
all the listed patterns. Every proper connected subtree also avoids
them, hence admits no departure cycle for any coefficients. This
applies to any nonconstant closed walk, allowing consecutive repeats,
since deleting repeats and extracting a cycle preserves the step tests.

We may use unit skew effects throughout. In fact multiply the rate at
$i$ by $a_i>0$ and put $x_j=c_j z_j$ with $c_j>0$. Starting with
both factors one at a root, on a parent--child edge $ij$ set
$c_j=1/(a_i|K_{ij}|)$ and $a_j=1/(c_i|K_{ji}|)$. This gives both
unit magnitudes. Write $D$ for the resulting diagonal damping.
Every principal submatrix of $D-K$ is invertible since its quadratic
form is positive definite. A community is therefore unique on its
support. In fact even two opposite departure arrows between
distinct communities are impossible. Their loss inequalities give
$(x-y)^\top(r(y)-r(x))\le0$, whereas the expression equals
$\sum_i d_i(x_i-y_i)^2>0$ in these coordinates.

We often denote an abundance by the vertex name. A \emph{fall} is
a strict decrease across one step. On a fall the source rate is zero
and the target rate is nonpositive. No rate constraint is imposed
on a species absent in both rows.

\begin{lemma}\label{variable}
Every species varies and every leaf switches membership.
\end{lemma}
\begin{proof}
Delete a constant species, absorbing its fixed effects into neighbouring
intercepts. Project the walk onto a component that varies. Discarding
repeats gives a smaller counterexample. If a leaf is always present,
its affine response can instead be substituted into its neighbour's
rate, increasing the damping by the reciprocal leaf damping. The
remaining walk still varies because the leaf depends on its neighbour.
\end{proof}

Thus for every vertex one can choose a target of a fall to its global
minimum. We fix such choices when comparing different vertices.
Also, every entry from zero has a last departure cyclically before
it, since the walk closes. For a leaf predator of a species $u$, the abundance is
$(u-l)_+/d_i$ when present, and zero otherwise, with $l=-b_i$.
Here $t_+=\max(t,0)$. By Lemma~\ref{variable} a loss occurs,
requiring $u\le l$. Thus $0\le\min u\le l$, the leaf is absent
at every minimum of $u$, and its hinge is zero at zero. A leaf prey
has the analogous form $(h-u)_+/d_i$, with $h=b_i$, and is absent
at every maximum of $u$. For the sum of active predator hinges
$P_t(s)$ on row $t$, a drop at a fixed argument $s$ requires a
target with $u<s$. Indeed a departing leaf that contributed at
$s$ has $u\le l<s$ there. For the corresponding prey sum $L_t(s)$
a drop requires $u>s$. These statements use only the departure test.

\subsection*{Pure branches}
At a vertex $u$ call a branch \emph{pure} if all edges in it,
including the attachment, point consistently away from or consistently
toward $u$. These are respectively a pure food branch and a pure
predator branch. We use the following argument from \cite{eight}.

\begin{lemma}\label{pure}
A pure food root can fall only on a rise of $u$. Every pure
predator branch attains its componentwise minimum whenever $u$
is minimal.
\end{lemma}
\begin{proof}
If a food root falls without a rise of $u$, the reduced damping
term forces a fall of some food of its own. Repetition is impossible
at a leaf.

For a pure predator branch, prescribe the input $u$ and a permitted
subset of its vertices. Set forbidden coordinates to zero. For the
others require zero rate on presence and nonpositive rate on absence.
There is a unique such solution. Indeed, for a permitted vertex with
parent abundance $w$, the response $v$ solves
\[
 d_i v+\sum_{j\ {\rm child}}v_j(v)=b_i+w
\]
if the right side exceeds the left side at zero, and is zero otherwise.
The child responses are continuous and nondecreasing by induction.
This gives a unique continuous nondecreasing response, and all
descendants are nondecreasing by composition. A forbidden vertex
has response zero with its descendants evaluated at that input.

Denote this solution by $Z(S,w)$ for permitted set $S$ and input
$w$, and put $m=\min u$. On a step with branch supports $S,T$
and target input $v$, the target solves the problem on $S\cup T$.
Indeed the only additional rate tests are for $S\setminus T$,
exactly the departures. Therefore
\[
 Z(S\cup T,m)\le Z(S\cup T,v)=Z(T,v)
\]
coordinatewise. The left side vanishes outside $T$, so uniqueness
on $T$ gives $Z(S\cup T,m)=Z(T,m)$. This identity still gives the
rate inequalities on the entire union. In particular any coordinate
lost between $Z(S,m)$ and $Z(T,m)$ has nonpositive target rate,
even if it was present at the original target.

Replace each branch row $Z(S,u)$ by $Z(S,m)\le Z(S,u)$.
Its support may shrink. The new rows form a closed departure
walk, allowing repeats, on a proper subtree with root intercept
$b_{\rm root}+m$. Minimality makes it constant. This lower bound
is attained at every minimum of $u$.
\end{proof}

We will also use the following two consequences.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{foodmin} If $y$ has no food and only pure predator
branches apart from one predator $x$, then $y$ is minimal at every
maximum of $x$. Compare a target of a fall to $\min y$ with any
higher $y$. The other predator pressures are minimal at the former
row. The rate comparison forces $x$ strictly smaller at the latter.
\item\label{predfall} If $x$ has no predators and only pure food
branches apart from one food $y$, then $x$ can fall only when $y$
falls. This follows by subtracting its two rate tests.
\end{enumerate}

\section{Reducing the geometry}\label{geometry}

A path has a \emph{turn} where two consecutive signs differ.
At a vertex $v$ mark the direction to $u$ if $v$ has some
other neighbour with the same sign as $u$ as seen from $v$.
A path of positive length is \emph{aligned} if each endpoint
marks the direction toward the other. One extra edge at each
end then exhibits the endpoints as turns on a longer path.

\begin{lemma}\label{span}
There is an aligned pair. Every such pair has distance $1,2$ or $4$.
\end{lemma}
\begin{proof}
For each mark from $v$ toward $u$ constrain a tentative root to
the component containing $v$ after deleting $vu$. Two such
constraints can be disjoint only if their defining vertices are
aligned. Pairwise intersecting subtrees have a common vertex.
Indeed, root the tree arbitrarily, take the vertex nearest this
root in each subtree, and choose a deepest such vertex. It belongs
to every subtree by considering a path to an intersection.
Thus without an aligned pair one can place the tentative root
so no vertex marks its parent. All branches there are pure.
On a fall to the minimum of the root, no food falls and no predator
rises by Lemma~\ref{pure}, which is impossible.

For the distance assertion use the path argument of \cite{path}.
For odd distance at least three, retain the four edges incident to
the two turns, collapsing the intervening odd path to its sign
product. This gives one of $P_1,\ldots,P_4$ up to reversal of the
vertex order. Reversal reverses the word and negates each sign.
For even distance at least six assume no such odd pair exists.
Any intervening turn is then at even distance from both ends,
since otherwise one odd distance is at least three. Between
the chosen turns the signs occur in equal consecutive pairs.
Reduce the distance to six by collapsing an interior pair and
one adjacent edge to that adjacent sign, preserving the end
signs. The three remaining pairs have eight sign choices, the
outer extra edges being forced. These are exactly
$P_5,\ldots,P_8$ and their reversals. Either case contradicts
avoidance. For clarity, in lexicographic order of $(a,t,b)$
with $-$ preceding $+$ the two lists of indices, up to reversal, are
\[
\begin{array}{c|rrrrrrrr}
 (-a,a,t,b,-b) &3&1&2&1&4&2&4&3\\
 (-a,a,a,t,t,b,b,-b)&7&5&6&5&8&6&8&7
\end{array}
\]
This path argument applies to any two turns on the same path,
since each turn marks the direction toward the other.
\end{proof}

Choose a longest aligned path. For length one, every outer branch
at either end is pure. Otherwise a mark toward that end would
pair with the far endpoint. For length $2k$ root at the midpoint
$c$. Any mark toward a parent at depth $h$ (the marking vertex's
depth) gives an aligned path of length $h+k$ to a far endpoint
in another branch. Hence $h\le k$, and for $k=2$ the value $h=1$
is forbidden. In particular outside the last possible marks all
branches are pure.

Two small configurations will be used repeatedly. Pattern $H$ is
an edge whose ends each have both a food and a predator apart from
that edge. For $S_+$ and $S_-$ take two arms of length two starting
with the same sign, one turning and the other straight, together with
a third edge of the opposite sign at their common centre. Extra links
can always be ignored when identifying a pattern.

\subsection{Length one}
Write $x\to y$ for the central link. Then $x$ has other food and
$y$ has other predators. Avoidance of $H$ says either $x$ has no
predators or $y$ has no food.

If $x$ has no predators it can fall only on a fall of $y$ by
\ref{predfall}. If $y$ has no food then $y$ is minimal at every
maximum of $x$ by \ref{foodmin}, so $x$ cannot leave its maximum.
If $y$ has food then its predators other than $x$ must be leaves
by avoidance of $S_\pm$ at $y$. Total predator pressure on $y$
cannot decrease when $y$ does not fall. When $y$ falls it must
increase strictly, since no food falls. This contradicts closure.

Otherwise $y$ has no food. The outer foods of $x$ are leaves by
avoidance of $S_\pm$ at $x$. Thus at a maximum of $x$ all its
foods, including $y$, are minimal. At a target of a fall to the
minimum of $x$ all its predators are minimal. The rate is strictly
lower at the former row, contradicting its zero value there and
nonpositive value at the latter.

\subsection{Length four}
Call a child of $c$ active if one of its children marks the
direction back to it. There are at least two active children.
Every vertex making such a mark has only the turning type of
neighbour. Indeed, take such a vertex and a marked vertex in
another active branch. Both length-two arms from $c$ are straight.
If the first endpoint had an additional neighbour of the opposite
type, we would obtain $D_{++},D_{-+},D_{+-}$ or $D_{--}$.
The two subscripts give the directions of the straight arms,
starting with the arm to the mixed endpoint.

Suppose $c$ eats an active child $a$. There is no mark from
$a$ toward $c$, so all other neighbours of $a$ are foods. Each
is a leaf or a turning vertex with no food and pure predator
branches outside. A straight continuation alongside a turning
one would give $S_+$ at $a$ with the short arm toward $c$.
Thus whenever $a$ is maximal all its foods are minimal by
\ref{foodmin} and the leaf property. Set
\[
 A=b_a+\sum_{y\ {\rm food\ of}\ a}\min y-d_a\max a.
\]
At any maximum of $a$, $c=A$ in abundance notation.
At any smaller positive $a$, and at a departure of $a$, we have
$c>A$. Therefore $a$ cannot fall on a step to the minimum of $c$,
since such a target would have $c>A$ whereas $\min c\le A$.

If an active child $b$ eats $c$, its other neighbours are
predators. By the same geometry each is a leaf or a top predator
with pure food branches outside. None of them can fall when $b$
does not fall. On a step to the minimum of $c$, $b$ cannot rise.
Compare its balances if already positive. If entering, compare
with its last departure. Through its absence and new appearance
the other predators have not fallen and its food $c$ is no higher
than at departure.

To see the last comparison explicitly, write $p$ for the other
predators' total abundance. At the target of entry,
$b_b+c-p=d_b b>0$ by resident balance. At the target of the last
departure this quantity was nonpositive. While $b$ is
absent and on entry, $b$ never falls, so neither does $p$. Entry
at $\min c$ is impossible.

All remaining branches of $c$ are pure. Hence on a fall to its
minimum there can be no food decrease or predator increase to
offset the drop in damping. This rules out length four.

\section{Length two and the branching alternatives}\label{two}

Write $w$ for abundance at the midpoint $c$, with intercept
$\theta$ and damping $d$. Each child has only pure outer branches.
A child is of kind $\PP$ if it eats $c$, and $\F$ if $c$ eats it.
At the child let $T$ consist of outer neighbours of the same
type as $c$ from the child's perspective, and let $J$ consist
of the rest. The child \emph{turns} if $T$ is nonempty, and is
\emph{mixed} if both sets are nonempty. At least two children
turn. Thus $T$ consists of private foods for $\PP$ and
private predators for $\F$, with the roles reversed for $J$.
With $T$ empty the branch is pure. A turning unmixed $\PP$
child can fall only when $w$ falls, by \ref{predfall}. A turning
unmixed $\F$ child is minimal at every maximum of $w$ by
\ref{foodmin}.

\begin{lemma}\label{restrictions}
The following restrictions hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If both kinds occur, a mixed child is alone in its kind.
In a kind containing a turn, every nonturning child is a leaf.
If two children are mixed, their $T$ sets consist of leaves,
and at most one of their $J$ sets contains a nonleaf.
\item If all children have the same kind, a mixed child's $T$
consists of leaves. Two mixed children force degree two at $c$.
With one mixed child every nonturning child is a leaf. If the
mixed child's $J$ contains a nonleaf, $c$ has degree two and
the other turning child's $T$ consists of leaves.
\end{enumerate}
\end{lemma}
\begin{proof}
In (a) another child of the same kind as a mixed child gives $H$.
A turn and a nonleaf straight child of the same kind give $S_\pm$
at $c$. With two mixed children, a nonleaf in $T$ at the $\F$
or $\PP$ child gives $C_-$ or $C_+$ respectively. Nonleaves in
both $J$ sets give $N$.

In (b) use a second turning child. At a mixed child the arm
through $c$ to the second child turns. A nonleaf member of $T$
would provide a straight arm, and $J$ provides the short opposite
edge. This is $S_\pm$. Two mixed children and a third neighbour of
$c$ give $A_\pm$. With one mixed child, another turn and a nonleaf
straight child give $B_\pm$. A nonleaf in the mixed child's $J$
together with a second turn and any third neighbour gives $E_\pm$.

Finally suppose the mixed child has a nonleaf in $J$ and the other
turn has a nonleaf in $T$. From the mixed child take three edges
through $c$ and the other turn to that latter nonleaf. The signs
are $+-+$ or $-+-$, so the product is the opposite of the first
sign. Collapse these three edges. The next edge beyond the nonleaf
now turns. The arm via $J$ is straight with the same starting sign
as the collapsed arm, while $T$ at the mixed child supplies the
short opposite edge. This is a signed expansion of $S_\pm$.
\end{proof}

\subsection{No mixed child}

If $c$ has only predators, sum the pressures of the turning children.
This sum cannot fall unless $w$ falls. At a target of a fall to
$\min w$ the remaining pressures are minimal. Thus the sum is
strictly higher there than at any larger $w$, by the rate tests at
$c$. Yet it cannot decrease through the minimum and the first
subsequent rise. If $c$ has only food, the turning foods are minimal
at $\max w$ and pure foods cannot fall when $w$ falls. Hence $w$
cannot leave its maximum.

Suppose both kinds occur. If only predators turn, the total
predator pressure cannot fall unless $w$ falls, by
Lemma~\ref{restrictions}(a). On a fall of $w$ all foods are in
pure branches, forcing a strict increase in pressure. If only foods
turn, every food is minimal at $\max w$ while every predator is
minimal at a fall to $\min w$. Comparison is impossible as in
length one. If both kinds turn, every food is minimal at $\max w$
and no predator falls on a nondecrease of $w$. A rise into the
maximum contradicts the preceding balance at positive $w$.
From zero compare instead with the last departure of $c$, since
no predator has fallen in the meantime.

\subsection{Both kinds with just one mixed child}

The mixed child is alone in its kind and at least one child of
the opposite kind turns. For a mixed $\PP$ child $x$, all food of
$c$ is minimal at $W=\max w$. Consequently $x$ then has a common
value $s$. At any smaller positive $w$ or a departure of $c$
the central test forces $x>s$. But a fall to the minimum of $x$
requires $w$ to fall. Indeed all its outer predators are minimal
there and no private food can fall. This gives a target with
$x>s$, contradicting the occurrence of $s$.

For a mixed $\F$ child $y$, a fall to $\min y$ requires $w$ to rise
by the same input comparison. No predator of $c$ can fall on a
nondecrease of $w$ and its only food is now minimal. Compare with
the preceding positive row or, from zero, the last departure of $c$.
Both give a contradiction.

\subsection{Two predator children}

Suppose $c$ has exactly two neighbours $x,z$, both of kind
$\PP$, and both $T$ sets consist of leaves. Their $J$ sets may have arbitrary pure predator
branches. Write $q_x$ for $w$ on a target of a fall to $\min x$,
and similarly for $q_z$. In each case $w$ falls, by the comparison
just used. At any maximum of $x$ we have $w>q_x$. Indeed its
private foods are minimal at the maximum, and the outer predators
are minimal at the chosen minimum. Subtract the rate tests at $x$.

On the other hand at a maximum of $x$, the sum $x+z$ is at least
its value at the chosen minimum of $z$. Indeed at a maximum of $x$ both $x$ and $z$ are at least their
values on that chosen row. There $w$ is positive or departing,
so $\theta-x-z\le d q_z$. At the maximum of $x$ we
have positive $w$, hence $w\le q_z$. This gives $q_x<q_z$ and
by symmetry $q_z<q_x$, an impossibility.

\section{A comparison at a fixed abundance}\label{barriersec}

We need two arguments that handle intervals of absence. In the
first, let $y$ be a mixed $\F$ child with only leaves outside $c$.
Write its rate on row $t$ as
\[
 B-e y-w+L_t(y)-P_t(y),
 \qquad R_t(s)=es-B+P_t(s).
\]
Here $L_t,P_t$ are the sums of active food and predator hinges
from Section~\ref{comparisons}. For instance
$P_t(s)=\sum_{i\ {\rm present\ predator\ leaf}}(s-l_i)_+/d_i$.
We evaluate the leaves present on row $t$ at a common argument
$s$, even when the actual abundance of $y$ differs from $s$.

\begin{lemma}\label{barrier}
Suppose $y=s>0$ and $w=q>0$ on some row. Assume
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $y\le s$ whenever $w$ is positive or $c$ departs,
\item every departure of $y$ has $w\le q$, and
\item on some target of a fall to $\min y$ we have $y<s$ and $w\le q$.
\end{enumerate}
These conditions are incompatible with the walk.
\end{lemma}
\begin{proof}
Set $p=es-B+q$. Our invariant on a row $t$ is
\[
 y>0,\qquad L_t(s)\ge p,\qquad w=0\ \Longrightarrow\ R_t(s)\ge p.
\]
Initially balance gives $L_t(s)=p+P_t(s)$ and $w=q>0$.

Suppose the next row has $y\le s$. Then $L(s)$ cannot drop.
A departure of $y$ requires $w\ge B+L(0)\ge es+q>q$ since
$P(0)=0$, impossible. With $y$ present and $w=0$ in that row,
$R(s)\ge R(y)=L(y)\ge L(s)\ge p$.

If instead the next row has $y>s$, both central abundances on
the step must be zero by (a). Indeed a positive source $w$
would make the target a departure of $c$. Thus the source
already satisfies $R(s)\ge p$. Now $P(s)$ cannot drop, so
$R(s)\ge p$. Presence is automatic and
$L(s)\ge L(y)=R(y)>R(s)$. This proves propagation through every
step. At the minimum in (c) the private predators vanish. Thus
$w=B-ey+L(y)\ge B-ey+p>q$, the required contradiction.
\end{proof}

\subsection{Only food at the centre, one mixed child with leaf neighbours}

All other children are minimal at $W=\max w$, by
Lemma~\ref{restrictions}(b) and \ref{foodmin}. By balance $y$
has a common value $s$ at $W$. Its value at every smaller positive
$w$ and at every departure of $c$ is strictly less, by subtraction
at $c$. Such a row exists since $w$ varies, so $s>\min y$.
Lemma~\ref{barrier} applies with $q=W$.

\subsection{Opposite mixed children with leaf neighbours at the food}

There are just two children by Lemma~\ref{restrictions}(a).
Let $x$ be the $\PP$ child and $y$ the $\F$ child. Suppose the
private neighbours of $y$ are leaves. As in the two-predator
case, on a fall to $\min x$ the central abundance falls to a
value $q_x$, and at $\max x$ it exceeds $q_x$. On a fall to
$\min y$ the central abundance rises to $q_y>0$. At the latter
target $x$ is at least as large and $y$ at most as large as at
the former. The central equation or departure inequality gives
$q_y\le q_x$. At any departure of $y$ the same comparison gives
$w\le q_x$.

At a maximum of $x$, $y=dw-\theta+\max x$. This strictly exceeds
$y$ at any departure of $c$ and at any positive $w\le q_x$.
Choose a row maximizing $y$ among positive $w$ and call its
values $(y,w)=(s,q)$. Thus $q>q_x$, $s>\min y$, and $s$ bounds
$y$ also at departures of $c$. Apply Lemma~\ref{barrier}.

\section{Adding predator pressures}\label{pressuresec}

The second argument allows arbitrary private food trees. In this
section a child $u$ has only predator leaves and pure food branches
outside $c$. Write its rate as
\[
 B+\sigma w+h-eu-P(u),\qquad
 \sigma=1\ \text{for }\PP,\quad \sigma=-1\ \text{for }\F .
\]
The sum $h$ of its private foods and the function $P$ of active
private predator hinges can both vary by row. Set $p=P(u)$,
the actual private pressure. Write $\Delta$ for target minus source.

\begin{lemma}\label{press}
For each step
\begin{equation}\label{rule}
 \Delta p\ge0\quad\text{if }\Delta u\ge0,\qquad
 \Delta p>\sigma\Delta w\quad\text{if }\Delta u<0.
\end{equation}
Retain the rows with $w>0$ and the first zero row after each
positive run. Each step with positive source $w$ is kept,
including each departure of $c$. From each departure target,
compare directly to the next positive row in cyclic order.
These are all consecutive comparisons on the retained walk.
Equal-$w$ comparisons are always original steps. On this longer comparison
\eqref{rule} still holds for kind $\F$. For kind $\PP$ it holds
if the private foods of $u$ are leaves.
\end{lemma}
\begin{proof}
On an actual step a predator leaf cannot fall on a nondecrease
of $u$. If $u$ falls then $\Delta h\ge0$, while the rate of $u$
changes from zero to a nonpositive value. This yields
$\Delta p\ge\sigma\Delta w+\Delta h-e\Delta u>\sigma\Delta w$,
also when $u$ departs.

For the longer comparison use subscripts 0 and 1 for the two
rows being compared. Throughout the interval starting at row 0
and excluding row 1, $w=0$. At each such row $t$ we have
$p_t\ge p_0$ since $\Delta w=0$ on the intervening steps, by \eqref{rule} on actual steps.

If $u_1\ge u_0$, initially $P_0(u_1)\ge p_0$. The bound at fixed
argument $u_1$ persists. A drop requires a target $u_t<u_1$,
where $P_t(u_1)\ge p_t\ge p_0$. On the final step there can be
no drop at this argument. Hence $p_1\ge p_0$.
If $u_1<u_0$ for kind $\F$, apply \eqref{rule} on the final step.
Pressure either does not decrease there or changes by more than
$-w_1$. This proves both claims for $\F$.

Suppose $u_1<u_0$ for kind $\PP$, with private foods given by
leaf hinges $L_t$. Then $u_0>0$. While $w$ stays zero,
a departure of $u$ would strictly increase pressure by
\eqref{rule} yet end with zero pressure since $P(0)=0$.
Thus $u$ stays positive until the last step. Initially
\[
 L_0(u_1)\ge L_0(u_0)=e u_0-B+p_0>e u_1-B+p_0.
\]
A drop at argument $u_1$ requires $u_t>u_1$. At any such
intermediate row balance gives
$L_t(u_1)\ge e u_t-B+p_t>e u_1-B+p_0$. On the last step no
drop at the argument is possible. Since $u$ is present or
departing at row 1, its rate gives
\[
 p_1\ge B+w_1+L_1(u_1)-e u_1>p_0+w_1,
\]
as required.
\end{proof}

On the comparisons of Lemma~\ref{press}, if $w$ changes then
the net food input to $c$ (food minus predators) changes strictly
in the same direction. This follows because at positive $w$ the
central equation is exact, and at a departure target the input
is at most $-\theta$. The latter target is precisely where we
begin a comparison across an interval of zeros. In symbols, for
net input $I$ we have $I=dw-\theta$ on positive rows and
$I\le-\theta$ at retained zero rows. Skipping the other zero rows
leaves a closed walk of comparisons which still contains every
fall of $w$. All subsequent sums of changes are along this walk.

\subsection{Two food children}

Suppose $c$ has exactly two neighbours, both of kind $\F$
and satisfying the hypotheses above. Denote their private
pressures by $p_1,p_2$. Use
\[
 V=w+p_1+p_2.
\]
On a rise of $w$ at most one child falls. Even that pressure
changes by more than $-\Delta w$, so $V$ increases strictly.
On a fall of $w$ at least one child falls, adding strictly more
pressure than the fall of $w$, while the other pressure cannot
decrease. At equal $w$ neither pressure decreases. Since $w$
varies the walk cannot close.

\subsection{Opposite children}

Suppose $c$ has exactly two neighbours, a $\PP$ child $x$
and an $\F$ child $y$, with only leaves outside at $x$. Use $V=p_x+p_y$.
On a rise of $w$ the difference $y-x$ increases. Thus a fall
of $y$ forces a fall of $x$, and the two strict inequalities
in \eqref{rule} add to a strict increase in $V$. If $y$ does
not fall neither pressure decreases. On a fall of $w$ the
difference decreases. A fall of $x$ then forces a fall of $y$,
again giving a strict increase. If $x$ does not fall neither
pressure decreases. At constant $w$ use \eqref{rule} directly.
Some actual step falls to the minimum of $x$. Its private predator
pressure vanishes there and its private foods cannot fall, so
$w$ falls. This step was retained and is strict, a contradiction.

\subsection{Only predators at the centre, one mixed child with leaf neighbours}

Let $x$ be the mixed child. Every other child is an unmixed
turn or a leaf and can fall only if $w$ falls. This also
precludes its decrease across the interval of zeros and return
to positive $w$, since each constituent step has $\Delta w\ge0$. On a rise of $w$ the central balance therefore
forces $x$ to fall. By \eqref{rule}, $V=p_x-w$ strictly increases.
On a fall of $w$, \eqref{rule} again makes $V$ strictly increase
whether $x$ falls or not. At constant $w$ it cannot decrease.

\begin{proof}[Completion of the necessity proof]
For clarity we account for every remaining case in
Lemma~\ref{restrictions}. With opposite kinds and two mixed
children, either the $\F$ child has only private leaves, handled
in Section~\ref{barriersec}, or the $\PP$ child does, handled
above. With one kind and two mixed children we have either the
two-predator comparison of Section~\ref{two} or the two-food
comparison above. Both arguments allow arbitrary pure branches
in the two $J$ sets. With one kind and just one mixed child,
a nonleaf in $J$ forces exactly two children with both $T$ sets
made of leaves, so the same two comparisons apply. Otherwise
the mixed child has only private leaves. Use
Section~\ref{barriersec} for $\F$ and the preceding paragraph
for $\PP$. All alternatives are excluded.
\end{proof}

\subsection*{Minimality of the list}
For completeness we specify the finite irredundancy check.
Every smaller signed odd pattern in a tree can be recovered
by deleting leaves and replacing consecutive triples of edges
whose two interior vertices have degree two by the product edge.
First prune to the subdivision and then shorten its links.
Each individual operation also gives a valid smaller pattern.
Encode a rooted tree by parentheses around the sorted list of
its child codes, each prefixed by the sign to that child.
Induction shows this identifies rooted isomorphism exactly.
Take the least code over roots for an unrooted tree.

Starting separately at each row of Table~\ref{list}, insert the
code and repeat with all one-step reductions of each newly
encountered tree. The only table code encountered is the initial
one. Table~\ref{reductions} gives the numbers of distinct proper
reductions. This computation needs neither equilibrium tests
nor a search in larger trees. It completes Theorem~\ref{main}.

\begin{table}[ht]
\centering\small
\caption{Numbers of proper reductions, in the indicated order.}\label{reductions}
\begin{tabular}{ll}
\toprule
Patterns & Counts\\
\midrule
$H,S_+,S_-$ & 15, 13, 13\\
$P_1,\ldots,P_4$ & 10, 11, 11, 10\\
$P_5,\ldots,P_8$ & 25, 28, 21, 25\\
$A_-,A_+,B_-,B_+,C_-,C_+$ & 25, 25, 26, 26, 29, 29\\
$D_{++},D_{-+},D_{+-},D_{--}$ & 25, 23, 23, 25\\
$E_-,E_+,N$ & 30, 30, 39\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{A reproducible check of the case split}
The proof above exhausts the alternatives without a search.
Here is a second way to check the bookkeeping directly from
Table~\ref{list}. At distance two, give each child a sign and
two digits in $\{0,1,2\}$ for $T,J$. Use zero for an empty set,
one for a nonempty set of leaves, and two if a nonleaf occurs.
To test for a pattern keep one longest arm of each type, truncated
to the indicated length from the child. This is a subtree because
the arms outside the child are pure. For the comparison arguments
the digits refer to \emph{all} neighbours, including those pruned.

Route a description to the following arguments whenever their
hypotheses hold. For this table a child is called simple if it is a leaf or
an unmixed turn.
\begin{center}
\small
\begin{tabular}{@{}p{.59\linewidth}r@{\quad}l@{}}
\toprule
Condition & Cases & Comparison\\
\midrule
No mixed child. If both kinds occur, each kind with
a turn consists of simple children & 283 & No mixed child\\
One mixed child alone in its kind, opposite children simple
& 128 & Both kinds, one mixed\\
One kind, one mixed child with private leaves only,
all others simple & 32 & Barrier or pressure\\
Two children, at least one mixed, both $T$ digits one,
same kind & 8 & Two predators or foods\\
Opposite mixed children, both $T$ digits one, one or both
$J$ digits one & 3 & Barrier or pressure\\
\bottomrule
\end{tabular}
\end{center}
Use the first applicable line. A failure to route has a witness
among at most four children, retaining two turns. In degree two
retain both children. For degree at least three proceed as follows.
With no mixed
child, keep a turn and a straight nonleaf child of its kind, an
opposite child and if needed a second turn. With two or more
mixed children and degree at least three, keep two and any third
child. With just one mixed child and one kind, keep that child,
another turn and a third child, choosing a straight nonleaf child
if one exists. With both kinds and one mixed child, keep it and
an opposite child. Retain also a second child of the mixed kind
or a nonsimple opposite child witnessing failure, and if needed
a second turn.

Of the $6097$ multisets of two to four children with at least two
turns, the five comparisons cover $454$. The remaining $5643$ truncated trees
each contain a pattern. The script \texttt{referee.py} verifies
this by trying all odd paths of the required sign, placing one
new vertex at a time and forbidding reuse except at the attachment.
It also reads the printed certificates directly, checks them by
integer determinants and finds the identity matrix of containments
among the 24 patterns. This audit checks which arguments apply.
The inequalities for the full branches are proved above.

There is also a check of the four-child bound independent of the
case split. In a multiset minimal under child deletion among
unrouted descriptions with at least two turns, no type occurs
four times. Removing one of four copies preserves degree at least
three, at least two turns, the set of types and every distinction
between zero, one and several in the table. Enumerate sorted lists
with each of the $18$ types used at most three times. Stop extending
a list as soon as it fails to route with at least two turns, since
no proper extension can then be minimal. Testing the deletions
gives $37$, $242$ and $36$ minimal failures of degrees $2,3,4$ respectively
and none of higher degree.

\section{Sharpness}\label{sharp}

Take $P_7$, the path $-++++++-$ with positions $0$ through $8$.
It has two turns at distance six. Trimming either end leaves at
most one turn. Contracting any triple gives $-++++-$, with
distance four. Each resulting path avoids the path patterns.
Indeed one can also check directly that the only six-vertex
subpaths of $-++++-$ have at most one turn. The branching
patterns cannot occur on a path. This gives the order lower
bound independently of the full irredundancy check.

Consider a departure cycle on this path. Every species varies and both
leaves switch as in Lemma~\ref{variable}. Two adjacent internal
species cannot both stay present. Eliminating such a pair from
all rows replaces three edges by a single edge of product sign
and adds positive damping at both ends. In unit skew coordinates
the new coefficient is the sign product divided by
$1+d_i d_{i+1}$ for the eliminated pair $i,i+1$. This follows
by solving their two linear equations as in Lemma~\ref{stretch}.
The projected walk still varies and would contradict the
exclusion just proved for the contracted path $-++++-$.

At most four of positions $1$ through $7$ can therefore be
permanent. For equality the only possible set is the odd
positions. Eliminating these independent vertices leaves on
the even positions rates $b'-Mx$ with
\[
 M=D_{\rm even}+K_{\rm even,odd}D_{\rm odd}^{-1}
                   K_{\rm even,odd}^{\top}.
\]
This matrix is symmetric positive definite. For a step from
$x$ to $y$ on the even positions, $(b'-My)^\top(x-y)\le0$ by
the departure test. Thus for $F(x)=b'^\top x-x^\top Mx/2$,
\[
 F(x)-F(y)\le-\tfrac12(x-y)^\top M(x-y)<0 .
\]
The walk cannot close. At most three species are permanent, so
at least six must switch. Each switcher must enter and thus
six serial steps are necessary.

\subsection*{Allowing simultaneous arrivals}
Here we give a finite check for the length lower bound.
Pad any shorter cycle to five rows by repeating rows. A
repetition changes no rate and introduces no new departure,
so the padded rows still meet all necessary tests.
Rotate to a loss of species 0 at row zero. Rank the five
abundances in each species column separately, using zero for
absence and consecutive positive ranks for distinct positive
values. Every column varies. For a column $X$ define
\[
 G(X)=\{(i,j):X_i>X_j\},\qquad
 U(X)=\{(i,j)\in G(X):X_j>0\ \text{or}\ X_{j-1}>0\},
\]
with indices modulo five. At a pair in $U(X)$ the larger
abundance gives rate zero while the smaller gives rate at most
zero. Hence the signed sum of neighbouring changes from $j$
to $i$ is strictly positive, by damping. At least one neighbour
must support that ordered pair. For sign $+$ its supported set
is $G$, for sign $-$ the reversed relation $G^\top$.

The following recursion gives the complete small calculation.
Use every nonconstant column in $\{0,\ldots,5\}^5$ whose positive
ranks have no gaps starting at 1. Begin with all states
$(X,\varnothing)$ where $X_0=0<X_4$.
For each successive link of sign $\sigma$ update the set of states by
\[
 (X,A)\ \longmapsto\
 \{(Y,G_{-\sigma}(X)):\ U(X)\subseteq A\cup G_{\sigma}(Y)\},
 \quad G_+=G,\quad G_-=G^\top .
\]
Use all columns $Y$, requiring a zero at the last vertex.
Here $A$ records the pairs supported from the left, so induction
retains every possible walk. There are 1080 columns.
Counting distinct states initially and after each of the eight
links gives
\[
124,\ 3244,\ 8206,\ 18454,\ 31534,\ 40686,\ 44534,\ 44066,\ 22739 .
\]
Zero final states satisfy $U(X)\subseteq A$. This last calculation
can be repeated by the short script \texttt{horizon.py} or checked
by the separate five-row bit-vector test. This proves
Theorem~\ref{bounds}.

\section{The shortest possible serial cycle}\label{budget}

For an individual tree, how many serial steps are needed when the
rates can be chosen? The following refinement uses a finite calculation
in addition to Theorem~\ref{main}.

\begin{theorem}[Computer-assisted]\label{shortest}
On any positive tree the minimum serial length is the smallest
number of steps in Table~\ref{list} among patterns matching that tree.
This holds for strict arrows and even for departure arrows restricted
to one entrant. Thus the possibilities are four, five and six, with
respectively five, ten and nine patterns attaining these lengths on
their own trees.
\end{theorem}

\begin{lemma}\label{core}
Under any of the three rules, also allowing the departure rule
with one entrant, require at most $s$ species to change membership.
If such trees exist then $s\ge2$, and the minimal ones under
$\preceq$ have at most $4s-6$ vertices.
One may impose an additional upper bound on cycle length.
\end{lemma}
\begin{proof}
Every nontrivial departure step $x\to y$ has at least one entrant
with positive rate at $x$. Indeed in skew coordinates
$(x-y)^\top(r(x)-r(y))<0$, and loss terms are nonnegative.
Thus upon projection to a component after deleting a constant
species every nontrivial step still has an entrant. For a serial
step this entrant is unique. Projection and extraction of a simple
cycle preserve the budgets. Every nontrivial cycle needs at least
two switchers, since a single switcher would have to leave on
a step without an entrant.

As in Lemma~\ref{variable} all species vary and all leaves switch.
Two adjacent degree-two permanent species are impossible since
we can eliminate them as in Section~\ref{sharp}. Form a core by
suppressing the permanent degree-two vertices. The other permanent
vertices have degree at least three, hence number at most $s-2$
by the leaf count. There are at most $2s-2$ core vertices and at
most one suppressed vertex per core edge.

Not every core edge can be subdivided. Otherwise all switchers
have the same colour in the bipartition. For $M=D-K$ and $J$ the
diagonal matrix of bipartition signs, $M^\top=JMJ$. This passes to
the Schur complement on the switchers, which would therefore be
symmetric. Its quadratic form is positive definite. Indeed extend
a vector on the switchers by values making its image under $M$
zero at permanent sites. The original quadratic form on that
extension equals the Schur form. The strictly increasing quadratic
potential of Section~\ref{sharp} now excludes the cycle. Hence we
need at most $2s-4$ subdivisions, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{shortest}]
The upper bound holds by lifting. It suffices to test serial
departure cycles with $m\le5$ steps. Take a least counterexample
to the proposed lower bound. Any smaller signed odd pattern
supporting a serial departure cycle of at most $m$ steps would
itself violate the lower bound, by transitivity. Thus all the
reductions of Lemma~\ref{core} apply.

The unique entrant has strictly positive rate at the source.
A species leaving cannot enter on the very next step. Between
two entries of one species there must be at least three steps,
counting the second entry. Thus $m\ge3$ and for $m\le5$ there
are exactly $m$ switchers, each entering once. Number them by
the row of entry, from 0. Each has a consecutive run of presence
of length between 1 and $m-2$.

At any permanent vertex we may complement abundance about a
sufficiently large constant. In detail take $x=a+Lz$ with diagonal
$L$ having entries $-1$ on complemented vertices and $1$ elsewhere,
and $a$ large on the former and zero elsewhere. Use rates
$Lr(a+Lz)$. Damping is unchanged, links become $LKL$ and missing
rate tests are unchanged. We may therefore set all edges to
permanent children positive as seen from the parent, working
outwards from switcher 0. We must check all inverse flips when
testing pattern containment.

The sign of every step change is forced \cite{arrival}. In the
tree on the old residents and the entrant, start at the entrant
with sign $+$. Pass from $i$ to $j$ multiplying by the sign of
$K_{ji}$. Other components stay fixed. Indeed each changing old
resident needs a neighbour supporting its change by damping
and the departure inequality. Such dependencies cannot backtrack,
so they lead to the entrant. A reached resident cannot stay
fixed with its parent changing since no child could change
through it, contradicting its own balance.

Here is the finite test. For each $m$ generate trees on $m+h$
vertices with $0\le h\le m-2$, keeping the last $h$ vertices
permanent and of degree at least three. Use all Pr\"ufer words
in which each of those labels occurs at least twice, retaining
one tree per isomorphism fixing switcher names. Try every proper
subset of edges for single subdivision by permanent vertices
and the $2^{m-1}$ remaining choices of signs. For every run length
assignment check that all losses decrease and every vertex both
increases and decreases during the tour. Call this the trace test.

Now enumerate rank columns as in Section~\ref{sharp}, with the
given presence masks and the prescribed step changes. Use the
same ordered-pair requirements $U$. In addition the input to
a species at the source of its entry must exceed that at the
target of its departure, so require a supporting neighbour
also for this comparison. At two tied positive ranks the neighbour
contributions to the difference must all vanish or have both signs.
Test these local conditions from the leaves. For each possible
parent column keep exactly the columns at the child for which a
choice of retained columns at its children passes the tests there.
Test the root without a parent. Induction gives all feasible
rank assignments for these necessary conditions.

\begin{center}
\small
\begin{tabular}{rrrrrrr}
\toprule
$m$ & Trees & Trace & Runs & Rank & Tours & Excluded by a flip\\
\midrule
3&64&0&0&0&0&0\\
4&3200&222&371&10&10&0\\
5&230976&51880&307830&2190&4180&140\\
\bottomrule
\end{tabular}
\end{center}
Trees include switcher names and normalized signs. For a check
on this column put $l=m+h-2$. The contribution at fixed $h$ is
\[
 2^{m-1}(2^{m+h-1}-1)\frac{l!}{h!}
 [z^l]e^{mz}(e^z-1-z)^h.
\]
Indeed the coefficient times $l!$ counts the words, with each
permanent label occurring at least twice. Every leaf is a switcher,
so an automorphism fixing switchers fixes every path between leaves
pointwise, hence the whole tree. This justifies division by $h!$.
The other factors count signs and proper subsets of edges.
Trace and Rank
count trees passing the respective tests. Runs and Tours count
tree and run length assignments passing those tests.
For each tree surviving Rank consider every flip of the permanent
vertices. If any flip avoids all 24 patterns then the tree is
impossible by Theorem~\ref{main}. This gives the last column.
In every remaining case every flip contains a table pattern of
length at most $m$, contradicting the counterexample. These tests
can be repeated with \texttt{budget.py} in the supplement.
\end{proof}

The theorem determines a minimum over coefficients. For example
$S_+$ admits a strict four-step cycle with simultaneous arrivals
at its table coefficients, although its serial minimum is five.
The four support masks are $11,13,37,19$ in cyclic order.

\section{Finding and realizing a pattern}\label{realize}

\subsection{Recognition}
Fix a pattern rooted at a leaf. For each directed host edge store
which rooted pattern components can be reached by a path beginning
with that edge. A component here consists of a child and everything
below it. The path ends at the image of its root and the component
must be matched on the far side of the final edge. Record separately
the four possibilities for parity and sign product.

To compute the message along $i$ to $j$, use the outgoing messages
at $j$ other than that back to $i$. Either extend one of their paths,
toggling parity and multiplying by the sign of $ij$, or stop at $j$.
Stopping for a component requires distinct outgoing branches for
its children, each with the required sign and odd parity. The
condition is exact by disjointness in a tree. A full match exists
when the unique child component of the pattern root is reachable
with the required odd parity and sign along some directed edge.

Compute both directions by a traversal toward an arbitrary host
root and a return traversal. For linear work at a vertex of large
degree, summarize a collection of outgoing branches by which
subsets of the at most two child requirements can be met
simultaneously for each component, together with the union of
its reachability messages. Merge two collections by taking
disjoint unions of feasible subsets. Prefix and suffix summaries
exclude each branch in constant time after linear preprocessing.
All tables have fixed size. Following successful choices recovers
an explicit match in linear time. The same proof works for the
finite union of all 24 tests. Applying it in order of certificate
length gives the minimum in Theorem~\ref{shortest}.

\subsection{Small rational coefficients on long paths}

To prove the bit bound we realize each expanded link in one
calculation. The point is to keep all interval determinants small
as rational numbers. Fix the starting example from Table~\ref{list}
and put $\eta=\min_i d_i/100$. A link with no interior vertices
is unchanged. On a link with $m=2k>0$ interior vertices, write
$s_0,\ldots,s_m$ for the signs in order and begin with unit
skew magnitudes. For the interior matrix $A=D-K$ the determinant
on any interval with successive dampings $a_1,\ldots,a_l$ is
the top left entry of
\[
 T(a_l)\cdots T(a_1),\qquad
 T(a)=\begin{pmatrix}a&1\\1&0\end{pmatrix}.
\]
This follows by expansion at the last site since opposite entries
have product $-1$. The top right and bottom left entries omit
the first and last sites respectively from the determinant.
An empty determinant is one.

For $0\le j\le k$ put $r_j=j\eta/k$. Set
\[
 t_j=\frac{r_j-r_{j-1}}{1-r_j r_{j-1}}\quad (1\le j\le k),
 \qquad t_{k+1}=0,\qquad
 a_{2j-1}=\frac{2t_j}{1-t_j^2},\quad a_{2j}=t_j+t_{j+1}.
\]
These dampings are positive. For the upper and lower unit
triangular shears $U(t),L(t)$ with off-diagonal entry $t$,
we have $T(b)T(a)=U(b)L(a)$ and
\[
 B(r)=U(r)L\left(\frac{2r}{1-r^2}\right)U(r)
 =\frac1{1-r^2}\begin{pmatrix}1+r^2&2r\\2r&1+r^2\end{pmatrix}.
\]
Since $B(t_j)B(r_{j-1})=B(r_j)$, the prefix through $2j$ is
\[
 T(a_{2j})\cdots T(a_1)=U(t_{j+1})B(r_j)U(-t_1).
\]
An odd prefix needs only one additional factor. An interval product is the product of a prefix
and the inverse of another, with determinants $\pm1$.
All these matrices therefore have bounded real entries and
rational numerators and denominators with $O(\log(2+k))$ bits.
For the full product $B(\eta)U(-t_1)$ the determinant of $A$ is
\[
 D_*=\frac{1+\eta^2}{1-\eta^2}<2
\]
and both off-diagonal entries of the product are below $3\eta$.

Change the last edge magnitude to $D_*$. This does not change $A$.
With a large positive integer $C$ take the internal intercept vector
$A(C\mathbf1)$. At given endpoint abundances $x,y$ the internal
solution is
\[
 z=C\mathbf1+A^{-1}(-s_0 x e_1+s_m D_* y e_m).
\]
By cofactor expansion, for $i\le j$ the entry $(A^{-1})_{ij}$
is the product of determinants on the intervals before $i$
and after $j$, times $s_i\cdots s_{j-1}/D_*$. In reverse order
negate each sign in the product. Indeed the cofactor forces every
edge of the connecting path and leaves the two intervals free.
Thus a single $C$ independent of $k$ makes all internal entries
positive on the finitely many original rows. The entries of $z$
still have the same logarithmic bit bound.

Substitution adds cross coefficients $\prod s_i$ and its negative.
The extra dampings are $(A^{-1})_{11}$ and
$D_*^2(A^{-1})_{mm}$, less than $3\eta$ and $6\eta$ respectively.
Deduct them as in Lemma~\ref{stretch}. There are at most three
incident pattern edges, so positive damping remains. Adjust the
left and right intercepts by $-s_0C$ and $s_mD_*C$.
Thus the original rates agree on every row. 

We give an exact attachment rule to include the remaining
species. This avoids multiplying new denominators down a long
branch. Include the full equilibrium in the rows realized above.
Every unused component has just one link to the matched subtree.
Root the component at this link, writing $i$ for the matched
vertex. Let $S_j$ denote the size of the subtree below each
outside vertex $j$, including $j$ itself. Use the same
$\epsilon>0$ everywhere outside, equal to the smallest current
damping divided by twice the host order. Set the damping of $j$
to $\epsilon$ and the skew magnitude on its link to its parent
to $\epsilon S_j$. Write $\tau_j$ for the product of signs read
from $j$ up to $i$.

Choose a common rational $H$ one larger than the greatest abundance
in the constructed rows. Set each outside intercept for balance
when the matched input is zero and all outside abundances equal
$H$. The response on every row is exactly
\[
 x_j=H+\tau_j x_i.
\]
Indeed the coefficient of $\epsilon\tau_j x_i$ in the outside
rate is $-1+S_j-\sum_{k\ {\rm child\ of}\ j} S_k=0$. All these
responses are positive. At $i$ the branches add a constant and
extra damping $\epsilon\sum_j S_j$, summing over the roots of
the attached components. Deduct these in advance. The damping
remains positive since the sum is at most the host order.

Finally clear coordinate denominators separately in each species
over the at most seven rows by a positive change of units. Then
clear rate denominators by positive row scaling. Both operations
preserve all signs. At a matched vertex only three matched links
are possible. All outside neighbours share the same denominators
up to divisibility, from $\epsilon,H$ and the coordinates of
the attachment. The same observation applies within a branch.
Taking least common multiples therefore preserves the logarithmic
bit bound even at high degree. This proves
Theorem~\ref{algorithm}. The final integer scaling need
not preserve skew symmetry.

\section{Disjoint patterns and long cycles}\label{packing}

Let $\tau(G)$ be the least number of vertices meeting every match,
including the interiors of its paths. Equivalently this many vertex
deletions are necessary and sufficient to leave a forest excluding
cycles at all parameters. Indeed a cycle on a forest projects, after
suppressing stationary steps, to a closed walk with at least one
step on some component. Conversely we can hold the other components
at fixed equilibria. This is a combinatorial diagnostic. No effect of
an actual ecological intervention is inferred.

\begin{proposition}\label{longer}
One can find in linear time a minimum set as above and $\tau(G)$
vertex-disjoint matches. When $\tau(G)>0$, some rational parameters
give a simple serial strict cycle of length at least $4^{\tau(G)}$
and a positive full equilibrium.
\end{proposition}
\begin{proof}
We spell out the usual greedy argument for subtrees to account for
the implicit family of matches. Root the host and work upwards.
Keep the connected piece at each vertex after branches already
processed and marked off have been removed. As soon as a match
occurs in the piece at $v$, select one, mark $v$ and discard the
entire piece. Each child piece was free of matches, so every
match in the discarded piece uses $v$. Every match that reaches
outside from this piece also uses $v$. This proves coverage, and
the disjoint selected matches give the reverse inequality.

To implement this test keep the rooted pieces on \emph{both} sides
of every cut pattern edge. Store the possibilities reachable from
the top vertex by each parity and sign, including length zero.
The path to a rooted piece meets it only at its root. Merge children
one by one. A first match spanning the new branch and the old part
splits at a pattern link using the new branch edge. Test the two
sides in the two summaries, prepending the new edge and reversing
the old path, hence changing the latter's sign just for odd length.
The joined path must have the prescribed odd length parity and sign.
This covers also a pattern vertex mapped to the top. The summary
itself updates by the one- and two-child rule above. Thus each
merge has constant cost. For recovery we can run the ordinary
recognizer again on each discarded piece, at total linear cost.

Use the realization above on each selected match separately.
Every leftover vertex starts as an isolated species with $b=d=1$
at abundance one. At first set all links between blocks to zero.
All combinations of cycle rows are equilibria and any one block
may advance by one step. To restore all links simultaneously let
$\delta$ be the minimum of one, the positive abundances (including
the full row) and all required strict rate margins. Write $B$ for
the maximum of one and the abundances, $\rho=\min(1,\min_i d_i)$,
$R=\max_i(d_i+\sum_j|K_{ij}|)$ and $n=|G|$. Use the skew realization
before integer scaling. Give each missing link skew magnitude
\[
 \epsilon=\frac{\delta\rho}{4(R+2)n^2 B}.
\]
On each support the new principal matrix of $D-K$ has inverse
of Euclidean norm at most $1/\rho$ by its quadratic form. Subtract
the old equations. The forcing has each coordinate bounded by
$n\epsilon B$, so each abundance changes by at most
$t=n^2\epsilon B/\rho$. All tested rate changes are bounded by
$(R+n\epsilon)t+n\epsilon B<\delta$. Thus all these arrows and
the full equilibrium persist, including when the matches are adjacent.

Finally extend the product construction of \cite{long} to unequal
lengths. Take the local cycles in nondecreasing order. For a tour
of length $L$ and a new coordinate of period $m$, take $m-1$ steps
in that coordinate before each old step. In the last column only,
shorten the run by $r=L(m-1)\bmod m$. The new coordinate closes and
there is no repetition since each old position is distinct and has
at most $m$ consecutive visits. The new length is $mL-r\ge4L$.
Indeed for $m=4$ the previous length is a multiple of four, and for
$m\ge5$ use $L\ge4$ and $m\le6$. This proves the lower bound.
At zero-based position $mi+j$ with $0\le j<m$, the old position is
$i$ and the new coordinate is $j-i\bmod m$, giving random access
without listing the tour.
\end{proof}

For example, the supplied 23-vertex tree contains disjoint
$H,S_+$ and $N$. Its certificate has
three marked vertices. The local lengths $4,5,6$ yield successive
lengths $4,19,109$. All 109 transitions can be checked over the
rationals after coupling the blocks.

\section{Increasing response functions}\label{nonlinear}

The tree obstruction also applies to a class of nonlinear models.
The restriction on the effect of an abundance is important here.
Each species $j$ has one response $g_j$ shared across the rates
it affects. Its coefficients in those rates can be different.
Consider per capita rates
\[
 r_i(x)=b_i-f_i(x_i)+\sum_{j\sim i}K_{ij}g_j(x_j),
\]
where $f_i,g_i$ are strictly increasing on $[0,\infty)$ and
vanish at zero. Interpret the three arrow tests directly on
equilibria, without imposing any smoothness.

\begin{theorem}\label{increasing}
Every departure cycle in this class requires one of the same
24 patterns. If each pair of functions is prescribed in advance
and has finite strictly positive right derivatives at zero,
every tree containing a pattern admits a serial strict cycle
of at most six steps and a simultaneous full equilibrium for
suitable intercepts and link coefficients, provided the functions
are continuous near zero.
\end{theorem}
\begin{proof}
First suppose a departure cycle is given. Change variables on its
rows to $u_i=g_i(x_i)$. At the finitely many sampled values of
$u_i$ the self term $f_i(x_i)$ is a strictly increasing function
of $u_i$. Interpolate it, including zero, by a continuous strictly
increasing unbounded function $F_i$ on $[0,\infty)$. All rate tests
on the rows are unchanged. Normalize the link magnitudes as in
Section~\ref{comparisons}, which preserves this form of self term.

For precision, take a least counterexample within the interpolated
class. Equilibria are unique on a support because for distinct
vectors there the scalar product of their difference with the rate
difference is strictly negative by skew symmetry. Constant species
can still be absorbed into intercepts. A permanent leaf with
response $v(u)=F_i^{-1}((b_i+s u)_+)$ where $s=\pm1$ contributes
$-s v(u)$ to its neighbour. This is nonincreasing, so absorbing
the value at zero into the intercept and subtracting the remaining
contribution from self-limitation preserves the class. The leaf
comparisons use the same responses on presence and zero on absence.
All drops at a fixed argument obey the same threshold tests.
In the pure predator argument replace $d_i v$ by $F_i(v)$.
The left side remains continuous, strictly increasing and unbounded,
so the comparison and projection proof goes through.

Every comparison in Sections~\ref{geometry}--\ref{pressuresec}
now uses the corresponding value of $F_i$ in place of linear
damping. In particular in Lemma~\ref{barrier} use
$p=F_y(s)-B+q$ and $R_t(s)=F_y(s)-B+P_t(s)$.
In Lemma~\ref{press} a fall gives
$\Delta p\ge\sigma\Delta w+\Delta h-\Delta F_u(u)>
\sigma\Delta w$, and the strict comparison across zeros uses
$F_u(u_0)>F_u(u_1)$. No comparison of two rates uses a common
slope of self-limitation. The geometry is unchanged. This proves
necessity.

For the converse fix a linear strict example with a full equilibrium,
writing its parameters as $\bar b,\bar d,\bar K$. Let
$\alpha_i=f_i'(0+)/\bar d_i>0$ and $\gamma_j=g_j'(0+)>0$.
For a common small $\epsilon>0$ take
\[
 b_i=\epsilon\alpha_i\bar b_i,\qquad
 K_{ij}=\alpha_i\bar K_{ij}/\gamma_j .
\]
At $x=\epsilon u$, dividing the new rates by $\epsilon\alpha_i$
gives uniform convergence on bounded nonnegative sets to the old
rates by the one-sided derivatives. On each old support the
resident equations in $u$ are thus
$\bar b_S-M_S u_S+e_\epsilon(u_S)=0$ with $M_S$ invertible
and $e_\epsilon$ uniformly small on a small closed ball around the
old positive solution. The map
$u_S\mapsto M_S^{-1}(\bar b_S+e_\epsilon(u_S))$ is continuous
and maps that ball into itself. Brouwer's fixed point theorem
gives a solution there. Choose the balls inside their positive
faces and small enough to preserve every strict rate sign, then
choose a common $\epsilon$ for all rows including full coexistence.
This proves sufficiency.
\end{proof}

The statement allows saturation of a common species response.
It imposes no conclusion for distinct response functions of one
species in different neighbours' rates. The graph of equilibrium
replacements is all that is asserted in Theorem~\ref{increasing}.

\section{One effect with a different response curve}\label{separate}

Now allow every interaction to have its own increasing response,
\[
 r_i(x)=b_i-F_i(x_i)+\sum_{j\sim i}s_{ij}h_{ij}(x_j),
 \qquad s_{ij}=\operatorname{sign}K_{ij},
\]
where the $F_i,h_{ij}$ are strictly increasing and zero at zero.
In particular $h_{ij}$ and $h_{kj}$ need not be proportional.
We still require opposite signs across each edge. All functions
and intercepts may be chosen in asking if a cycle is possible.

\begin{theorem}\label{different}
The minimal patterns under $\preceq$ for this class are the 24
of Table~\ref{list} with $N$ removed and the following two added.
\[
\begin{array}{cl}
 U & \texttt{01 02 31 42 15 26 57}\\
 V & \texttt{01 20 31 24 15 62 57}
\end{array}
\]
A departure cycle is possible exactly when one of the 25 patterns
matches. In that case there is a serial strict cycle of at most
six steps with linear self-limitation and at most one nonlinear
effect, of the form $a x/(1+x)$ in magnitude. The order bound
nine and the length bound six remain sharp.
\end{theorem}

\subsection{The two examples}

In $U$ write the species in order as $w,u,v,p,q,f,z,g$. The centre
$w$ eats $u,v$. Each has an additional predator and a private
food. Only the food $f$ itself has food. Use rates in that order
\[
\begin{array}{ll}
 -7-w+u+v, & 721-u-960w/(1+w)-p+f,\\
 126-v-10w-q+z, &122u-128-p,\\
 30v-39-q, &833-278u-f+14173g,\\
 2961-201v-8z, &273-f-g .
\end{array}
\]
Read across each line. The five successive rows below give a
strict serial cycle. The last columns are the rate of the next
entrant and the rates of species lost on arrival at that row.
\[
\begin{array}{rrrrrrrrrr}
\toprule
 w&u&v&p&q&f&z&g&\text{Entry}&\text{Loss}\\
\midrule
 1&3&5&238&111&0&0&0&273&-1\\
 1&3&5&238&111&0&0&273&1956&\\
 3&1&9&0&231&0&144&273&3869784&-6\\
 47&53&1&0&0&272&345&1&6338&-9\\
 11&2&16&116&0&277&0&0&441&-255,-4\\
\bottomrule
\end{array}
\]
Substitution gives zero resident rates. For $V$ complement $v$
about 17 as in Section~\ref{budget}. Only linear terms involve
$v$ so the transformed functions are valid on the entire orthant.
All missing rate tests agree. Both trees avoid Table~\ref{list}
by the same pruning and contraction check as before. Thus even
one saturating interaction can change the answer.

We record why a signed odd expansion is sufficient in the larger
class. First scale the rates, with the same positive weights as
in Corollary~\ref{connect}, to make the magnitudes equal on each
edge. On the saturating incidence use the coefficient multiplying
the response when computing these weights. This works on a tree
and does not rescale the arguments of the functions.
On the special link replace the input $x_j$ by
$g(x_j)=x_j/(1+x_j)$ in Lemma~\ref{stretch}, both in the original
link and on the new edge incident to $j$. Keep the reverse
interaction linear. The extra self term at $j$ is now a small
positive multiple of $g(x_j)$. Subtract it from the original
self-limitation. This preserves strict increase for sufficiently
small multiplier since $g$ has derivative at most one. For
longer expansions leave this end edge alone and expand the
remaining linear links, choosing small enough damping corrections
to keep the self terms strictly increasing. Unused vertices can
be kept absent. This argument gives upward closure in the larger
class. For the stronger conclusion with linear self-limitation we
will show that the old patterns and \emph{literal} copies of $U,V$
already suffice.

\subsection{Necessity with separate responses}

Suppose a least tree has a departure cycle, avoids the original
24 patterns under $\preceq$, and contains neither $U$ nor $V$
literally. As before we can interpolate all the functions at
the finite inputs used, extending them continuously and strictly
increasingly without bound. A positive support determines its
equilibrium uniquely. Indeed if two solutions differed at a
vertex, some neighbour would support that difference, by strict
self-limitation. This cannot terminate or backtrack on the tree.
More generally a leaf permanently present can be absorbed into
self-limitation since its effect composed with its response is
nonincreasing. Subtract the constant at zero as before.
For pure predator branches the child terms in the monotone
response recursion are now increasing functions of the child
responses. Their monotonicity suffices for the same projection.
Every private leaf contribution is still zero on absence and a
monotone threshold response on presence. Its drop at a fixed
argument obeys exactly the old rule.

Here are details of which other comparisons need adjustment.
At a chosen centre use each child's \emph{effect magnitude}
on the centre as its abundance coordinate in the central rate.
Strict order, zero and presence are preserved. In the child's
rate the central term becomes $\sigma a(w)$ for its own increasing
function $a$ with $a(0)=0$. All private inputs denote effect
magnitudes as well. We choose these coordinates afresh for each
local comparison, never adding magnitudes measured at different
centres. In particular the length-one argument with a sum
of pressures uses only the inputs to one vertex, and at length
four the threshold $A$ bounds the effect of $c$ on its child,
equivalently ordering central abundances. The two-predator
argument compares $q_x,q_z$ in central abundance units, using
only the order of each separate response. In the barrier argument
replace $w,q$ in the child's rate and threshold by $a(w),a(q)$.
In the application with opposite kinds the comparison on $y$
uses the central rate, so the ordering of $w$ is unchanged.

Thus all arguments up to Section~\ref{pressuresec} still apply.
For one mixed predator child with only leaves outside, the
pressure proof uses just one central effect. Replace $w$ in
that proof and in $p_x-w$ by $a(w)$. For opposite mixed children
the case with a nonleaf private food of the food child now gives
$V$ directly. For two mixed food children, a nonleaf in either
private food set gives $U$. The remaining two food cases
require the following arguments.

\subsubsection*{Both food children have only private leaves}
Keep the rows with $w>0$ and the departure targets of $c$.
Write $y,t$ for the children. On a fall to the minimum of either,
$w$ rises, since private predator pressure vanishes there and
private food cannot fall. Thus the target is kept. Maximize $y$
on kept rows, with values $y=s_y,w=q_y$. At that row the central
input is at least the input at every target of a fall to $\min t$.
Consequently $q_y>0$ and it bounds $w$ from above at all such
targets. Moreover $s_y>\min y$. Otherwise a fall to $\min t$
would reach both global minima together with positive $w$.
No central departure would then be possible, and with $w$
always positive a rise could not reach the smallest input.
The same conclusions hold with $y,t$ exchanged.
If $q_y\ge q_t$, all targets of falls to $\min y$ have
$w\le q_y$, including every departure of $y$ if it ever leaves.
Apply Lemma~\ref{barrier} to $y$. If $q_t>q_y$, apply it to $t$.

\subsubsection*{Only one food child is mixed and has a nonleaf private food}
By Lemma~\ref{restrictions} there are exactly two children.
The unmixed child $t$ has only private predator leaves. Write
the rates at $y,t$ respectively as
\[
 B+h-a(w)-E(y)-P(y),\qquad C-b(w)-F(t)-Q(t),
\]
where $h$ is the total private food input, $P,Q$ are the current
sums of active predator responses, and $E,F$ are increasing
self terms. Among targets of falls to $\min y=m$ take a row
$H$ with smallest $w=q$. Again $w$ has risen, so $q>0$.
At $W=\max w$ the child $t$ is minimal. Thus $y$ there exceeds
its value at every smaller positive $w$ and every central
departure, by the central rate. Since $w$ varies, $W>q$.
At $W$ we have $h>l:=a(q)+E(m)-B$, whereas $h\le l$ at $H$.

Put $t_*=t(H)$ and $K=Q_H(t_*)$. Call a row marked here if
\[
 h\le l \quad\text{or}\quad(y=0\ \text{and}\ w<q).
\]
At a marked row $t<t_*$ implies $w\le q$. Indeed for $y>0$
this follows from its rate and $h\le l$. For $y=0$ we have
$m=0$, and $w>q$ would force $t>t_*$ by the central equation.

On entering the marked rows from outside, $w$ falls to below
$q$ and $y$ does not decrease. To see this with $h\le l$ at
the target, $h$ has dropped, so $y$ rises. Its balance gives
$w<q$ since $y>m$. If $y$ was present already, $w$ fell since
private predator pressure did not decrease. Otherwise the
unmarked source had $w\ge q$. In the other case of the mark,
$y=0,w<q$, the child cannot just have departed by the choice of
$q$. Hence the source again had $y=0,w\ge q$.

We claim that at every marked row $t>0$ and $Q(t_*)>K$.
Start at $W$, where the row is unmarked. Upon entering the
marked rows, the central balance or departure inequality forces
$t$ to fall and $t<t_*$. In particular $t_*>0$ and
$C=b(q)+F(t_*)+K>b(q)$. At any marked target with $t<t_*$
and positive preceding $t$, departure of $t$ is impossible
since $w\le q$ and $Q(0)=0$. Its balance then gives
$Q(t_*)\ge Q(t)>K$. This proves the claim on entry and also
propagates it at all subsequent marked targets with $t<t_*$.
If $t\ge t_*$ instead, the strict inequality at the preceding
marked row already implies $t_*>0$ since $Q(0)=0$ on every row.
The fixed-argument pressure cannot decrease on this step. This
completes the induction. Row $H$ is marked and contradicts the
claim.

\begin{proof}[Conclusion of Theorem~\ref{different}]
All remaining cases have been excluded. This proves the stronger
literal alternative. Outside a literal copy of $U$ or $V$, keep
all unused species absent on every cycle row, with unit linear
damping, unit link magnitudes and sufficiently negative intercepts.
This leaves every tested rate unchanged and proves the realization
assertion.
Deleting vertex 8 from $N$ gives $V$ up to relabelling.
Together with transitivity and the expansion argument this proves
the claimed characterization under $\preceq$. Pruning and
contraction give pairwise incomparability of the 25 patterns.
The path $P_7$ still requires order nine. The five-row check
still applies because a strictly larger net input requires a
supporting neighbour even with separate increasing responses.
This proves both lower bounds.
\end{proof}

\subsection{Any two nonproportional effects suffice}

The difference between Theorems~\ref{increasing} and \ref{different}
does not require a particular shape of saturation.

\begin{proposition}\label{anypair}
Prescribe any two continuous strictly increasing responses to $w$,
zero at zero and not proportional. On $U$ one can assign them in
some order to the two rates affected by $w$ and realize a five-step
serial strict cycle. All remaining interactions may be linear, and
only one leaf needs the freedom of nonlinear self-limitation.
\end{proposition}
\begin{proof}
Call the responses $\alpha,\beta$. After possibly interchanging
them there exist $0<a<b<d<c$ such that
\[
 A:=\alpha(b)-\alpha(a)>B:=\alpha(c)-\alpha(d),\qquad
 C:=\beta(b)-\beta(a)<D:=\beta(c)-\beta(d).
\]
Indeed if both functions bisected every interval at the same
point, then $\alpha\circ\beta^{-1}$ would preserve midpoints on
its range of definition and hence be affine by continuity and
dyadic subdivision. Take an interval with different bisection
points and choose $b,d$ strictly between them.

Use rows indexed by $a,b,c,d$ in that order with $w$ equal to
the index. Duplicate row $a$ to allow a separate entry of $g$.
Choose $0<h<d-b$, $B/A<r<1$ and a large $L>0$. Set
\[
\begin{array}{c|cccc}
 &a&b&c&d\\\hline
 u&1+h&1&1+h+c-a+L&1+rh\\
 v&1+L&1+L+b-a+h&1&1+L+d-a+h(1-r)
\end{array}
\]
so the central rate $a-u_a-v_a-w+u+v$ vanishes.
Then $u_b<u_d<u_a<u_c$ and $v_c<v_a<v_b<v_d$.
Use rates
\[
 \alpha(b)-\alpha(w)+e(u_b-u)-p+f,\qquad
 \beta(d)-\beta(w)+e(v_d-v)-q+z
\]
at $u,v$, respectively. Choose $e>0$ small. Use $p$ only at $a,d$
and $q$ only at $a,b$, with
\begin{align*}
 p_a&=A-eh,& B+e(u_c-u_d)&<p_d<r p_a,\\
 q_a&=\beta(d)-\beta(a)+e(v_d-v_a),&
 \frac{v_b-v_c}{v_a-v_c}q_a&<q_b<\beta(c)-\beta(b)-e(v_b-v_c).
\end{align*}
Choose $L$ first. At $e=0$ the first interval is nonempty
by $B<rA$, and in the second the multiplier of $q_a$ tends
to one as $L$ grows. The limiting gap is $D-C>0$. With such
an $L$ fixed, choose $e>0$ sufficiently small depending on $L$. Linear predator responses
through the displayed pairs have positive slopes, with zero
crossings strictly between $u_b,u_d$ and $v_c,v_a$ respectively.
Take each predator's rate to be that affine response minus its
abundance. This gives strict entry and loss signs.

Balance now fixes positive $f_c<f_d$ and $z_b<z_c$, with these
foods zero elsewhere. Indeed
\begin{align*}
 f_c&=\alpha(c)-\alpha(b)+e(u_c-u_b),&
 f_d&=\alpha(d)-\alpha(b)+e(u_d-u_b)+p_d,\\
 z_b&=q_b+\beta(b)-\beta(d)+e(v_b-v_d),&
 z_c&=\beta(c)-\beta(d)+e(v_c-v_d).
\end{align*}
For $v_b<T<v_d$ give $z$ rate $T-v-F(z)$ where $F$ increases
through $(0,0),(z_b,T-v_b),(z_c,T-v_c)$, with linear interpolation
and positive continuation slope. For $u_d<j<u_a$ give $f$ rate
$k(j-u)-f+g$ with $k=f_d/(j-u_d)$. Set
$g_c=f_c+k(u_c-j)$. Choose $f_c<H<f_d$ and give $g$ rate
$H-f-\lambda g$ with $\lambda=(H-f_c)/g_c$. Use $g=0$ at $d$
and the first copy of $a$, and $H/\lambda$ at the second copy
and at $b$. These rates give the same presences and strict tests
as in the numerical example. In particular $f$ can enter from
$b$ and is lost at the first copy of $a$.
\end{proof}

This statement allows all other parameters to depend on the two
functions. For example the pair $w,w/(1+\kappa w)$ works for
every $\kappa>0$. There is no uniform bound here on the resulting
abundances as $\kappa$ tends to zero.

\section{How often does the tree rule out cycles?}\label{count}

We return to the linear model and count negative trees, those permitting no
departure cycle at any coefficients. For example, at ten vertices
there are 7026 negative trees out of 24635 up to isomorphism.
Giving equal weight instead to each labelled tree and orientation
makes the negative fraction $9872539280/51200000000$.

\begin{theorem}\label{probability}
For a uniform labelled tree on $n$ vertices with independent
fair edge directions, the probability of a negative tree is
\[
 (C+o(1))\,n/2^{n-1},\qquad C\simeq30.45894.
\]
An exact expression for $C$ is given below.
\end{theorem}

We first make explicit why the structural cases above can be
counted as disjoint classes. A negative tree must obey every
restriction used to reach an exclusion case, as each violation
exhibits a listed positive pattern. Conversely, take the trees
described by the following rules, with pure branches beyond
the stated attachments.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item With no aligned pair use a root with pure branches. At
length one impose the exclusions of $H$ and $S_\pm$.
\item At length two use the two alternatives of
Lemma~\ref{restrictions}, in each case requiring at least two
turning children.
\item At length four require two or more active arms. Each is a
straight first pair of edges to each grandchild. The grandchildren
are leaves or turns with only turning continuations, at least one
turn in each active arm. All other arms are pure.
\end{itemize}

These descriptions are closed under taking connected subtrees.
Here are details since the exclusion proofs assumed a least
counterexample. None of the descriptions permits a literal $H$
or $S_\pm$. At length two, $H$ would require a mixed child and
both signs remaining at the centre. An $S_\pm$ at the centre is
excluded directly. At a child it requires a turn via the centre
and a nonleaf in $T$ at a mixed child. That requires a second
child of the same kind, where the leaf restriction applies.
At length four all continuations through the first level are
straight, and at an active child no straight continuation through
a grandchild occurs alongside a turning one. Inside pure branches
no such configuration can start. Thus every restriction to length
at most one is covered.

It suffices to prune one leaf at a time. While length two persists,
the midpoint is unchanged. Removing a child outright only removes
a leaf. If this leaves one kind where there were two, no mixed
child can remain, since it would have been alone in its kind.
Otherwise each private set can only shrink. An unmixed turn losing
its turn becomes a leaf. A mixed child losing its last straight
neighbour becomes an unmixed turn. If this leaves one mixed
child where there were two of the same kind, both $T$ sets
already consist of leaves and the centre has degree two.

A mixed child losing its last turning neighbour can become a
straight nonleaf. With both kinds it was alone in its kind, so
no turn of that kind remains. With one kind, a second mixed
child would have forced degree two and the loss would leave
only one turn. Thus if length two persists in this case, no
child is mixed and arbitrary pure branches are allowed. For
example, let $c$ eat three children, each with a private predator
leaf, and let the first also have a private food leaf. Pruning
the first predator leaves two turns and one straight nonleaf.
This is the unmixed case of Lemma~\ref{restrictions}(b).
At length four an active arm losing its last turn becomes pure.
If length two remains instead, the new midpoint is an originally
active child, since the only marks toward the old centre were
at depth two. All other arms at the old centre are now pure.
At the new midpoint there are leaves and unmixed turns on one
side and one child of the opposite kind, the old centre,
with pure branches outside. The old centre survives this single
leaf deletion because it had at least two active arms. This too is allowed. The claimed
midpoint uniqueness at length $2k$ follows because, viewed from
one midpoint, all marks toward parents have depth at most $k$.
The ends of another longest aligned path cannot be ancestor and
descendant, and must both lie at depth $k$ in distinct arms.

A least positive connected subtree of any described tree would
therefore itself be described. The comparisons of
Sections~\ref{comparisons}--\ref{pressuresec} apply to it and give
a contradiction. The rules characterize the negative trees.

\subsection*{Counting formulas}
Write $x$ for a vertex and use either ordinary series for
isomorphism classes or exponential series for labelled objects.
For a class $U$ with zero constant term let $M(U)$ count unordered
collections, including the empty one. Let $M_2(U)$ count
collections of size two. In the labelled case these are
$e^U,U^2/2$. In the ordinary case they are
\[
 \exp\left(\sum_{j\ge1} U(x^j)/j\right),
 \qquad (U^2+U(x^2))/2 .
\]
Indeed each isomorphism class of size $a$ contributes a factor
$(1-x^a)^{-1}$ to the collection series. For pairs one counts
ordered pairs and corrects the diagonal.

Set
\[
\begin{gathered}
 R=xM(R),\quad A=M(R),\quad B=M(x),\quad
 U=R-x,\quad E=M(U),\quad T_2=E-1-U,\\
 V=x(B-1),\qquad W=x(A-1)^2,\quad J=x(B-1)^2,\\
 K_0=x(A-1)(B-1),\qquad Y=xB(E-1).
\end{gathered}
\]
Here $R$ is a rooted tree with edge directions fixed by the
choice of pure branch. A turning unmixed child has series $U$,
or $V$ if its private neighbours must be leaves. A mixed child
has series $W$, reduced to $K_0$ when its turning set consists
of leaves and to $J$ when all its private neighbours are leaves.
An active arm at length four has series $Y$.

The series of negative trees is the sum of
\begin{align*}
 N_0&=xA^2-R^2,\\
 N_1&=x^2(A-1)^2(2B-1),\\
 N_{2u}&=2x\big[AT_2+JB(E-1)+(K_0-J)V+M_2(K_0)\big],\\
 N_{2m}&=x\big[2BT_2(A-1)+B^2(E-1)^2+2WB(E-1)
                      +J^2+2J(K_0-J)\big],\\
 N_4&=xA^2\big[M(Y)^2-1-2Y\big].
\end{align*}
For $N_0$ count valid roots and subtract adjacent valid pairs.
The valid roots form a nonempty connected subtree by the
half-tree argument. Even up to isomorphism the difference is
one. There is an invariant valid vertex, since the centre of
that subtree is a vertex or an edge whose ends cannot be
exchanged. Pair each other valid vertex with its edge toward the
fixed one, equivariantly. An adjacent pair of valid roots gives
two pure rooted trees, one pointing into the consumer and the
other away from the food. Similarly the series of all oriented
trees is $Z-Z^2$ with $Z=xM(Z)^2$.

At length one the aligned edge is unique. Each end has a nonempty
turning collection. Either neither has other inputs or just one
does, in which case its turning collection consists of leaves.
For uniform kind at length two the terms count no mixed child,
one with private leaves, one with a long straight branch, or two.
For both kinds, first count the possibilities without mixed
children, with turns of just one or both kinds. Then count one
mixed child alone on its side, or two with at least one having
only private leaves. Finally at length four select at least two
active arms of either sign and any number of pure arms.
As a check, a separate enumeration using centroids and signed
subdivision matched the formulas for both labelling conventions
through order 21. At that order there are $653\,869\,010$ negative
trees among $695\,808\,554\,300$ isomorphism classes.
The formulas themselves require no enumeration of individual trees.

\begin{proof}[Proof of Theorem~\ref{probability}]
In the labelled formulas substitute $R=r$, $A=e^r$, $B=e^x$,
$E=e^{r-x}$ and $Y=r-xe^x$, using $x e^R=R$ for the last
identity on the solution. Call the resulting sum $\Phi(x,r)$.
It is entire. We claim
\[
 C=\partial_r\Phi(e^{-1},1).
\]
For fixed $a\ge0,b\ge1$ and $n\ge a+b$, Lagrange inversion for
$R=xe^R$ gives
\[
 [x^n]\,x^a R^b=\frac{b(n-a)^{n-a-b-1}}{(n-a-b)!}.
\]
Dividing by $n^{n-1}/n!$ gives a limit of $be^{-a}$, bounded
above by $b$ since $n!/(n-a-b)!\le n^{a+b}$ when $n>a+b$.
At equality the quotient is at most one. For $b=0$ the limit
is zero and the quotient is at most one. Absolute convergence
of the original and differentiated series at $(1,1)$ permits
termwise passage to the limit. Thus the negative labelled count
is asymptotic to $C n^{n-1}$. The total is $2^{n-1}n^{n-2}$ by
Cayley's formula. This proves the claim.
\end{proof}

The limit concerns random maps with rates chosen after observing
the map. No probability distribution on the rates, or on paths of
community assembly, enters this calculation.

\subsection*{The change for separate increasing effects}
For the model of Theorem~\ref{different}, subtract from the linear
negative series exactly
\[
 x\big(M_2(K_0)-M_2(J)\big)+xJ(K_0-J).
\]
Indeed the two new patterns require two mixed children about
the same midpoint. Neither can arise by pruning a length-four
tree since such a reduction leaves at most one mixed child.
At length two the first term counts two food children, at least
one with a nonleaf private food. The second counts opposite kinds
with a nonleaf private food at the food child. These are precisely
the two newly positive cases. In particular $U$ and $V$
themselves lie in the negative linear classes counted by the
first and second terms respectively. At order ten there are respectively
27 and 23 such trees up to isomorphism, reducing the negative
count from 7026 to 6976.

\section{How many disjoint patterns?}\label{density}

We can count the entire distribution of the transversal number
from the linear negative class. The answer for labelled trees
involves a single saddle point.

\begin{theorem}\label{typical}
Under the assumptions of Theorem~\ref{probability} there are
constants $\mu$ and $v$ with
\[
 0.09402418<\mu<0.09402419,\qquad 0.00939906<v<0.00939907
\]
such that $(\tau(G)-\mu n)/\sqrt n$ converges in distribution to a
centred normal variable of variance $v$. The probability of
$|\tau(G)/n-\mu|>\delta$ decays exponentially for each $\delta>0$.
In particular, with exponentially high probability some rates give
a serial strict cycle of at least $2^{0.188n}$ steps together with
a positive full equilibrium.
\end{theorem}

\begin{proof}
Let $N(z)$ be the labelled negative series just computed and set
\[
 D(z)=zN'(z),\qquad H(z)=z\exp(2D(z))-D(z).
\]
Here $D$ counts rooted negative trees. The second series counts
positive rooted trees in which every child subtree is negative.
In particular its coefficients are nonnegative. Orders six and
seven both occur, by rooting a six-vertex pattern and optionally
adding a leaf at its root.

Run the greedy procedure of Proposition~\ref{longer} on a rooted
tree. Cut each edge between a marked vertex and its parent.
The remaining component containing the original root has type
$D$ if unmarked at the root and type $H$ otherwise. All other
components have type $H$ with their roots at the cut. Conversely
every such decomposition is valid. All proper child subtrees within
each component are negative, so the marks are recovered from the
bottom up. At any vertex attach an unordered collection of further
marked trees, with either orientation on each joining edge. With
$u$ marking each selection, the generating function $T$ for
all rooted trees graded by $\tau$ thus satisfies
\[
 Y=x\exp(2uH(Y)),\qquad T(x,u)=D(Y)+uH(Y).
\]
There are $n$ root choices for every labelled tree and $\tau$ is
independent of that choice. By Lagrange inversion the probability
generating polynomial is the ratio $a_n(u)/a_n(1)$, where
\[
 a_n(u)=[x^n]T(x,u)=\frac1n[z^{n-1}]
 \big(D'(z)+uH'(z)\big)\exp(2nuH(z)).
\]

For positive $u$ near one choose $r=r(u)>0$ with
$2urH'(r)=1$. At $u=1$ the equation is equivalent to
$r\exp(2D(r))=1/2$, since
\[
 2rH'(r)-1=(1+2rD'(r))(2r\exp(2D(r))-1).
\]
There is a unique solution $r_0$ in $(0,1/3)$, using
$D(r)\ge r$. Our functions are analytic on $|z|<1/e$ by
the counting formulas. Put
\[
 V=2u\big(rH'(r)+r^2H''(r)\big)>0.
\]
In particular $r$ varies smoothly near one. Uniformly for real
$u$ in a small closed interval about one,
\[
 a_n(u)\sim
 \frac{r(D'(r)+uH'(r))}{\sqrt{2\pi V}\,n^{3/2}}
 \exp\!\big(n(2uH(r)-\log r)\big).
\]
Indeed on the circle $z=r e^{it}$ the exponent after removing its
value at zero and dividing by $n$ is
$2u(H(r e^{it})-H(r))-it=-Vt^2/2+O(|t|^3)$.
Away from zero in $[-\pi,\pi]$ its real part is uniformly negative
by the positive terms of orders six and seven. Near zero use a
bound $-c t^2$ on the real part and substitute $t=s/\sqrt n$.
The Gaussian integral gives the stated equivalent, with uniform
bounds by compactness.

Set $u=e^s$ and $f(s)=2uH(r)-\log r$. Differentiation gives
$f'=2uH(r)$ and $d\log r/ds=-1/V$. Hence
\[
 \mu=f'(0)=1-2D(r_0),\qquad
 v=f''(0)=\mu-(1+2r_0D'(r_0))^{-2},
\]
using the factored equation for $V$ at $u=1$. Strict positivity
of $v$ also follows by strict Cauchy--Schwarz on the zeroth,
first and second moments of weights $2[z^j]H(z)\,r_0^j$.
The moments are $\mu,1,V(1)$ respectively.
Taking the ratio at $u=\exp(s/\sqrt n)$ and at one, and centring,
gives convergence of the moment generating functions to
$\exp(vs^2/2)$. This proves the normal limit. Using fixed small
positive and negative $s$ instead gives both exponential tail
bounds by Markov's inequality.

For the numerical bounds use $N(1/3)<1000$ by substitution
of $R\le1$, $A,E<3$, $B<2$ and $Y\le1$ in the five counts.
For $0<r<1/4$ the tails after degree 140 for both $D(r)$ and
$rD'(r)$ are bounded by $1000\cdot141^2(3r)^{141}$, by maximizing
$j^2(3r)^j$ over $j\ge141$. Rational bisection starting at
$[0.20,0.21]$ gives $0.202073659165124021<r_0<0.202073659165124022$
and the stated bounds, with details in \texttt{density.py}.
Proposition~\ref{longer} and $\mu>0.094$ give the last assertion.
\end{proof}

\subsection*{Counting up to isomorphism}
Here is an ordinary series version for the finite distribution.
Write $M$ for the collection operator with both $x,u$ replaced
by $x^j,u^j$ in its $j$th summand. Let $P$ count trees marked at
the root, including the weight of that mark. Evaluate the five
negative formulas with a vertex replaced by
$X=x M(P)^2$, giving an unrooted series $A_*$.
Write $F$ for the same count with a distinguished vertex of the
negative component. To compute it replace $X$ by $(1+h)X$
and take the coefficient of $h$, passing $h^j$ into the $j$th
summand of $M$. Thus attachments are never pointed. The equations are
\[
 P=u\big(XM(F)^2-F\big),\qquad T=F+P .
\]
They follow by the same decomposition into components. For
unrooted trees the answer is
\[
 T-T^2+(1-u)(F^2-F+A_*).
\]
Indeed subtract trees with a distinguished edge from those with a
distinguished vertex, using the invariant vertex argument as before.
Cutting a distinguished oriented edge gives an ordered pair. If
either root is marked in the separate greedy runs, their marked
sets already cover every match. Otherwise an extra selection is
needed exactly when the two residual components joined along
the edge are positive. Such a match is disjoint from all matches
already selected, and marking one endpoint suffices. The
exceptional pairs therefore have series $F^2-(F-A_*)$ before
this extra selection, since $F-A_*$ counts decorated negative
components with distinguished edge. This gives the formula.
For example at order twelve the counts for $\tau=0,1,2$ are
$57014,433402,1764$. In the last case two six-vertex patterns
are joined at a unique bisecting edge.

\section*{Verification and scope}
From the source directory run \texttt{python3 -B anc/referee.py main.tex}
to check the printed table directly and \texttt{python3 -B anc/verify.py}
for the standard replay. The following checks have distinct roles.
The files are in the \texttt{anc} directory.
\begin{center}
\small
\begin{tabular}{@{}p{.36\linewidth}p{.58\linewidth}@{}}
\toprule
File & Scope\\
\midrule
\texttt{referee.py} & Equilibria and strict signs from Table~\ref{list},
direct pairwise containment and short branching cases\\
\texttt{minimal.py}, \texttt{local.py} & Counts of proper reductions
in Table~\ref{reductions} and identification of the named local shapes, respectively\\
\texttt{horizon.py}, \texttt{FiveRows.lean} & Five-row exclusion on
$P_7$, allowing simultaneous entries\\
\texttt{budget.py} & Short serial cycles on reduced trees\\
\texttt{Pure.lean}, \texttt{Pressure.lean} & Branch lowering and local
inequalities under the stated hypotheses\\
\bottomrule
\end{tabular}
\end{center}
Use \texttt{python3 -B anc/verify.py --expanded} to include the Python serial
search. Run \texttt{python3 -B anc/instructions.py} for instructions,
including the separate Lean checks. For the independent C++ checks
we include the output logs only. The supplement
also gives the nonlinear examples, counting recursions and
implementations of recognition, packing and realization.
The catalogue and the necessity proof are independent of the
prior negative censuses. A second check of Theorem~\ref{shortest}
generates cores by recursive partitions of switcher labels and
uses the opposite normalization of permanent signs. All intermediate
counts agree. The two packing distributions agree with centroid
enumeration through order 21. A Lean development proves the equilibrium and step signs
for the printed rational data after clearing denominators and
relating the integer residuals to the real rates. For pure predator
branches it proves monotonicity and the lowering argument given
existence on permitted sets and the smaller-tree hypothesis.
It also checks
Lemma~\ref{barrier}, the pressure comparison and its three
applications, and the marked-row argument for separate responses,
from local order and balance hypotheses. A separate
bit-vector check uses Lean's native certificate evaluation.
The checks also cover the two-predator comparison, both
applications of the barrier and the local inequalities for
the other cases of Sections~\ref{geometry} and~\ref{two}.
The geometry and the passage from tree walks to the local
hypotheses remain on paper. This is not an end-to-end formal verification.
The conclusions concern freedom to choose the rates. They do
not imply that a specified ecological community follows an
equilibrium replacement sequence.

\section*{Research disclosure}
This work is AI-generated. No human authorship or understanding is claimed.
OpenAI Codex developed the arguments, implemented the searches and
verification software, and prepared this manuscript.
Claude Fable 5.2 reviewed necessity. Claude Opus 5.6 read a
subsequent revision through the sharpness proof and the source
of the independent table check. A further Opus 5.6 review of the
later sections identified a missing pruning case in the counting
proof, corrected here. GPT-6.3 Astra and Gemini Carbon each
read the subsequent draft and the direct table checker. Codex
assessed the reports,
revised the manuscript and ran the checks. The work builds
on earlier AI-generated manuscripts and computations in the same
project. No independent human review is claimed.

\end{document}